\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cJ}{\mathcal{J}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\Ear}{E_{\mathrm{ar}}}
\newcommand{\Ean}{E_{\mathrm{an}}}
\newcommand{\Einf}{E_\infty'}
\newcommand{\wbar}{\bar w_H}
\newcommand{\rbar}{\bar r}
\newcommand{\Ht}{\mathcal{H}}
\newcommand{\Dl}{\mathfrak{D}_\ell}
\newcommand{\ridoutid}{}
\newcommand{\leanurl}{\url{https://github.com/telaviv/padic-log-irrationality-exponent}}
\newcommand{\leancommit}{\texttt{00be693}}

\hypersetup{pdftitle={The l-adic irrationality exponent of l-adic logarithms of rational numbers is two},pdfauthor={Shawn Krisman}}

\begin{document}

\title[The $\ell$-adic irrationality exponent of $\log_\ell r$]{The $\ell$-adic irrationality exponent of $\ell$-adic
logarithms of rational numbers is two}

\author{Shawn Krisman}


\begin{abstract}
Let $r\ne1$ be a positive rational number and $\ell$ a prime that divides neither the numerator nor the denominator
of $r$. We prove that the $\ell$-adic irrationality exponent of the $\ell$-adic logarithm $\log_\ell r$ equals $2$:
for every $\varepsilon>0$, $|p-q\log_\ell r|_\ell>\max(|p|,|q|)^{-2-\varepsilon}$ for all integers $p,q$ with
$\max(|p|,|q|)$ sufficiently large. As far as we know, no $\ell$-adic logarithm of a rational number was previously known
to have exponent $2$; earlier bounds give $2+\delta$, and only for $r$ that are $\ell$-adically very close to $1$
compared with their height. We prove an $S$-adic version with several primes and with denominator factors, a mixed
real and $\ell$-adic Ridout inequality
$|\log r-p/q|\cdot s_D(q)^{-1}\cdot\prod_{\ell\in P}|p-q\log_\ell r|_\ell>q^{-2-\varepsilon}$ for
$|p-q\log r|\ll q$, which contains the bound $\mu(\log r)=2$ of Liu, Jiang and Zhang and the denominator form of
Ridout's theorem for $\log r$, and an $S$-adic Roth inequality for the pair $(\log r,(\log_\ell r)_{\ell\in P})$. All
exponents are sharp (for the purely $\ell$-adic statement when $P\ne\varnothing$), and the results extend to $u\log s+v$ with rational $u\ne0$, $v$. The proof transports the
interpolation-determinant method of OpenAI and of Liu, Jiang and Zhang to $\ell$-adic targets. The interpolation
points $j\log_\ell r$ all lie in one $\ell$-adic disc, so the $\ell$-adic analytic bound has no radius cost; for the
purely $\ell$-adic statement the archimedean place enters only through Hadamard's inequality. We also give a heuristic explanation of why,
for this method, the $\ell$-adic target $\log_\ell r$ takes the place of the numerator target $0$ of Ridout's
theorem, which remains out of reach for $\log r$. The single-prime cases of the main theorems, and the sharpness of the
exponent, are formally verified in Lean~4 with Mathlib.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In this paper $\log$ is the natural logarithm and $\NN=\{0,1,2,\dots\}$. For a prime $\ell$, $v_\ell$ is the
$\ell$-adic valuation and $|\cdot|_\ell$ the absolute value on $\QQ_\ell$ with $|\ell|_\ell=\ell^{-1}$. For
$(p,q)\in\ZZ^2$ put $\Ht(p,q)=\max(|p|,|q|)$. For $y\in\QQ_\ell$, the \emph{$\ell$-adic irrationality exponent}
$\mu_\ell(y)$ is the supremum of the real numbers $\mu$ for which
\[
|p-qy|_\ell\le\Ht(p,q)^{-\mu}
\]
holds for infinitely many pairs $(p,q)\in\ZZ\times(\ZZ\setminus\{0\})$. This is the $\ell$-adic analogue of the usual
irrationality exponent $\mu(x)$ of a real number $x$. For $y\in\ZZ_\ell\setminus\QQ$,
Minkowski's theorem gives $\mu_\ell(y)\ge2$ (see the proof of Proposition~\ref{prop:sharp}), and $\mu_\ell(y)=2$ for Haar-almost every
$y$ (Lutz \cite{Lut55}; Kleinbock and Tomanov \cite{KT07} for the $S$-arithmetic and multiplicative versions). For
algebraic irrational $y\in\QQ_\ell$, $\mu_\ell(y)=2$ is Ridout's $\ell$-adic version of Roth's theorem \cite{Rid58}.

Let $r=r_1/r_2$ with coprime positive integers $r_1,r_2$ and $r\ne1$, and let $\ell$ be a prime with
$\ell\nmid r_1r_2$. The $\ell$-adic logarithm of $r$ is
\[
\log_\ell r=\frac1N\sum_{k\ge1}\frac{(-1)^{k-1}}k\,(r^N-1)^k\in\ZZ_\ell,
\]
where $N=\ell-1$ if $\ell$ is odd and $N=2$ if $\ell=2$; this is the Iwasawa logarithm (Section~\ref{sec:padic}). It is irrational, and in fact transcendental, by Mahler's theorem on the
$\ell$-adic exponential function \cite{Mah32}. Our main result determines its irrationality exponent, and more
generally gives an $S$-adic lower bound with several primes. For a finite set $D$ of primes and an integer $q\ne0$, let
$s_D(q)=\prod_{\ell\in D}\ell^{v_\ell(q)}=\prod_{\ell\in D}|q|_\ell^{-1}$ be the $D$-part of $q$.

\begin{theorem}\label{thm:main}
Let $r=r_1/r_2\in\QQ_{>0}\setminus\{1\}$ with coprime positive integers $r_1,r_2$. Let $D$ and $P$ be finite sets of
primes such that $\ell\nmid r_1r_2$ for every $\ell\in P$, and let $\varepsilon>0$. Then there is
$H_0=H_0(r,D,P,\varepsilon)$ such that
\begin{equation}\label{eq:main}
\prod_{\ell\in D}|q|_\ell\cdot\prod_{\ell\in P}|p-q\log_\ell r|_\ell>\Ht(p,q)^{-2-\varepsilon}
\end{equation}
for all $(p,q)\in\ZZ\times(\ZZ\setminus\{0\})$ with $\Ht(p,q)\ge H_0$.
\end{theorem}

The sets $D$ and $P$ may intersect, and $p,q$ need not be coprime. For $P=\varnothing$ the statement is trivial, since
$\prod_{\ell\in D}|q|_\ell\ge1/|q|$. Theorem~\ref{thm:main} is ineffective, like all results below.

For the next statement we extend $\log_\ell$ to $\QQ_\ell^\times$ by $\log_\ell\ell=0$; then also $\log_\ell(-1)=0$, and
$\log_\ell r=\log_\ell\bigl(|r|\,\ell^{-v_\ell(r)}\bigr)$ for $r\in\QQ^\times$.

\begin{corollary}\label{cor:mu}
Let $\ell$ be a prime and $r\in\QQ^\times\setminus\pm\ell^{\ZZ}$. Then
\[
\mu_\ell(\log_\ell r)=2.
\]
Moreover, for all $\Omega>0$ and $\varepsilon>0$: if $q$ is large enough and $|p|\le\Omega q$, then
$|p-q\log_\ell r|_\ell>q^{-2-\varepsilon}$; and there are infinitely many coprime pairs $(p,q)$ with $q\ge1$,
$|p|\le\Omega q$ and $|p-q\log_\ell r|_\ell\le q^{-2+\varepsilon}$.
\end{corollary}

For example, $\mu_3(\log_32)=\mu_2(\log_23)=\mu_5(\log_5(3/2))=\mu_7(\log_7 10)=2$. The upper bounds hold for all pairs and
the lower bound $\mu_\ell\ge2$ is attained by coprime pairs, so the value does not depend on whether coprimality is
required. The second statement of Corollary~\ref{cor:mu} is not a direct consequence of Minkowski's theorem: it uses
the lower bound for the first minimum that Theorem~\ref{thm:main} provides (Proposition~\ref{prop:window}).

\subsection*{A mixed Ridout theorem}
Write $\xi=\log r\in\RR$. One rational number $p/q$ can approximate $\xi$ at the real place and $\log_\ell r$ at the
primes $\ell\in P$, and it can have a large $D$-part in its denominator. The next theorem bounds all of this at once.

\begin{theorem}\label{thm:mixed}
Let $r$, $D$, $P$ be as in Theorem~\ref{thm:main}, let $\Omega\ge1$ and $\varepsilon>0$. Then there is
$Q=Q(r,D,P,\Omega,\varepsilon)$ such that
\begin{equation}\label{eq:mixed}
\Bigl|\xi-\frac pq\Bigr|\cdot\prod_{\ell\in D}|q|_\ell\cdot\prod_{\ell\in P}|p-q\log_\ell r|_\ell>q^{-2-\varepsilon}
\end{equation}
for all integers $q\ge Q$ and $p$ with $|p-q\xi|\le\Omega q$. The fraction $p/q$ need not be reduced.
\end{theorem}

In Ridout's notation, with $n_\ell=v_\ell(p-q\log_\ell r)$, \eqref{eq:mixed} reads
$|\xi-p/q|>s_D(q)\prod_{\ell\in P}\ell^{n_\ell}\,q^{-2-\varepsilon}$. For $D=P=\varnothing$ it is the theorem
$\mu(\log r)=2$ of Liu, Jiang and Zhang \cite{LJZ}, and for $P=\varnothing$ it is the denominator form of Ridout's
theorem for $\log r$ proved in \cite{KriR} (outside the window $|p-q\xi|\le\Omega q$ the case $P=\varnothing$ is
trivial). Theorems~\ref{thm:main} and~\ref{thm:mixed} combine into an $S$-adic Roth inequality for the pair
$(\xi,(\log_\ell r)_{\ell\in P})$.

\begin{corollary}\label{cor:roth}
Let $r$, $D$, $P$ be as in Theorem~\ref{thm:main} and $\varepsilon>0$. There is $H_0$ such that
\begin{equation}\label{eq:roth}
\min\Bigl(1,\Bigl|\xi-\frac pq\Bigr|\Bigr)\cdot\prod_{\ell\in D}|q|_\ell\cdot\prod_{\ell\in P}|p-q\log_\ell r|_\ell
>\Ht(p,q)^{-2-\varepsilon}
\end{equation}
for all $p\in\ZZ$ and $q\ge1$ with $\Ht(p,q)\ge H_0$.
\end{corollary}

For coprime $p,q$ and $y\in\ZZ_\ell$ one has $|p-qy|_\ell=\min(1,|y-p/q|_\ell)$ (if $\ell\mid q$ both sides equal $1$),
so for $D=\varnothing$ and reduced fractions \eqref{eq:roth} has exactly the shape of the $S$-adic Roth theorem
\cite[Ch.~7]{Lan83}, with the transcendental targets $\xi$ at $\infty$ and $\log_\ell r$ at $\ell\in P$.

\begin{corollary}\label{cor:conv}
Let $r$, $D$, $P$ be as in Theorem~\ref{thm:main}, and let $p_k/q_k$ be fractions, not necessarily reduced, with
$q_k\to\infty$ and $|\xi-p_k/q_k|\le q_k^{-2}$; for instance the continued-fraction convergents of $\xi$. Then
\[
\log s_D(q_k)+\sum_{\ell\in P}v_\ell(p_k-q_k\log_\ell r)\log\ell=o(\log q_k).
\]
If instead $|\xi-p_k/q_k|\le q_k^{-1-\delta}$ with $0<\delta\le1$, the left side is at most $(1-\delta+o(1))\log q_k$.
\end{corollary}

So the numerators of the convergents of $\log r$ are not unusually close to $q_k\log_\ell r$ $\ell$-adically. All
results extend to rational linear combinations of logarithms.

\begin{theorem}\label{thm:linear}
Let $s=s_1/s_2\in\QQ_{>0}\setminus\{1\}$ with coprime positive integers $s_1,s_2$, let $u\in\QQ\setminus\{0\}$ and
$v\in\QQ$, and put $x=u\log s+v\in\RR$ and $x_\ell=u\log_\ell s+v\in\QQ_\ell$. Let $D$ and $P$ be finite sets of
primes with $\ell\nmid s_1s_2$ for $\ell\in P$. Then Theorems~\ref{thm:main} and~\ref{thm:mixed} and
Corollaries~\ref{cor:roth} and~\ref{cor:conv} hold with $(\xi,\log_\ell r)$ replaced by $(x,x_\ell)$, with thresholds
that may depend on $u$ and $v$.
\end{theorem}

If $s_1,\dots,s_n$ are positive rationals prime to every $\ell\in P$ and $c_1,\dots,c_n\in\QQ$ satisfy
$\sum_kc_k\log s_k\ne0$, then with $d$ a common denominator of the $c_k$ and $s=\prod_ks_k^{dc_k}$ we have
$\sum_kc_k\log s_k=d^{-1}\log s$ and, since $\log_\ell$ is a homomorphism on $\ZZ_\ell^\times$,
$\sum_kc_k\log_\ell s_k=d^{-1}\log_\ell s$; so Theorem~\ref{thm:linear} applies to these pairs.

The exponent $2$ is best possible in Theorems~\ref{thm:main} (when $P\ne\varnothing$) and~\ref{thm:mixed} (when
$D\cup P\ne\varnothing$) and in Corollaries~\ref{cor:mu} and~\ref{cor:roth}: for $D\cup P\ne\varnothing$ there are infinitely many coprime pairs
with $|p-q\xi|\le1/2$ and left side of \eqref{eq:mixed} at most $q^{-2}$, and for $P\ne\varnothing$ there are infinitely
many coprime pairs with $\prod_{\ell\in P}|p-q\log_\ell r|_\ell\le\Ht(p,q)^{-2}$ (Proposition~\ref{prop:sharp}).

\subsection*{Context: Ridout's theorem and its two halves}
Ridout \cite{Rid57,Rid58} proved that for an algebraic irrational number $\alpha$, finite sets $P,D$ of primes and
$\varepsilon>0$, $|\alpha-p/q|>s_P(|p|)\,s_D(q)\,q^{-2-\varepsilon}$ for all large $q$ and $p\ne0$. In $\ell$-adic language, the
factor $s_D(q)$ rewards fractions that are $\ell$-adically close to $\infty$, and the factor $s_P(|p|)$ rewards fractions
that are $\ell$-adically close to $0$. Yu \cite{YuR} recently proved both halves for $\alpha=\pi$, building on the theorem
$\mu(\pi)=2$ of OpenAI \cite{OAI} and on his base-$b$ result \cite{Yu}. For $\log r$ the denominator half is proved in
\cite{KriR}, which also shows that Yu's mechanism for the numerator half cannot work for logarithms (the walls
recalled in Section~\ref{sec:targets}). Theorem~\ref{thm:mixed} shows that the method does give an $\ell$-adic factor for
$\log r$, but for the target $\log_\ell r$ rather than $0$: at $\ell$, the admissible targets are $\infty$ (the denominator
form), $\log_\ell r$ (this paper), but not $0$. For $\pi$ the second and third targets coincide, because the
multiplicative centres of Yu's interpolation are all equal to $1$ and $\log_\ell1=0$ (Section~\ref{sec:targets}).
Theorem~\ref{thm:mixed} gives no information about numerators (Proposition~\ref{prop:nonum}).

\subsection*{Prior work}
For general $r$ the only result on $\log_\ell r$ that we found in the literature is qualitative: $\log_\ell r\notin\QQ$
(indeed $\log_\ell r$ is transcendental), which follows from Mahler's theorem that the $\ell$-adic exponential function takes
transcendental values at nonzero algebraic points of its disc of convergence \cite{Mah32}. Quantitative results come
from Pad\'e approximation and from the theory of $G$-functions, and they require $r=1+\alpha$ with $\alpha$ $\ell$-adically
small compared with its height. Flicker's $\ell$-adic version of the Nurmagomedov--Galochkin theorem \cite{Fli77} gives
exponent $2+\varepsilon$ for $r=1+a\ell^n$ with $n\ge n_0(a,\varepsilon)$; Paloj\"arvi and Sepp\"al\"a \cite{PS21} give explicit
measures, with exponent $2+\varepsilon$ under a smallness condition, for example
$|\lambda_1\log_{11}(1+11^{25})-\lambda_0|_{11}>\Ht(\lambda_0,\lambda_1)^{-2.1}$ for $\Ht\ge3\cdot10^{1672}$
\cite[Ex.~9.1 of the arXiv version]{PS21}. Related Pad\'e and $G$-function bounds, at one or several places, are due to Bombieri \cite{Bom81},
Heimonen, Matala-aho and V\"a\"an\"anen \cite{HMV93}, V\"a\"an\"anen \cite{Vaa18}, Kawashima \cite{Kaw19} and Kawashima and Po\"els \cite{KP23}. For a fixed $r$ these results give
$\mu_\ell(\log_\ell r)\le2+\delta(r)$ with $\delta(r)>0$, and nothing at all when $r$ is not close to $1$ (for instance
$r=2$, $\ell=3$); replacing $r$ by a power does not help, since $v_\ell(r^N-1)$ grows at most like $\log N$ while the height of
$r^N$ grows like $N$. Lower bounds for $\ell$-adic linear forms in logarithms of algebraic numbers (for example Bugeaud and
Laurent \cite{BL96}) concern homogeneous forms $\sum_ib_i\log_\ell\alpha_i$ and do not cover $p-q\log_\ell r$, and we did
not find a finite upper bound for $\mu_\ell(\log_\ell r)$ for general $r$ in the literature. At the real place, the
analogue of Theorem~\ref{thm:mixed} for $e^3$ (places $\infty$ and $3$) is suggested by numerical evidence in a paper of
Roy on adelic approximation to values of the exponential function \cite{Roy20}.

At the archimedean place, OpenAI \cite{OAI} proved $\mu(\pi)=2$ by a separated-weight interpolation theorem combined with
Laurent's interpolation determinants \cite{Lau91}. Liu, Jiang and Zhang \cite{LJZ} extended the interpolation theorem to
moving centres and proved $\mu(\log r)=2$, and Chudnovsky \cite{Chu30820} proved the analogue for linear forms in several
logarithms. Yu proved $\mu_b(\pi)=1$ \cite{Yu} and Ridout's theorem for $\pi$ \cite{YuR}. We transferred Yu's base-$b$ result
\cite{Kri} and the denominator half of his Ridout theorem \cite{KriR} to $\log r$. None of these works has an $\ell$-adic
target other than $0$ and $\infty$.

The references \cite{OAI,LJZ,Yu,YuR,Chu30820,Kri,KriR} are recent preprints that have not been peer-reviewed;
\cite{OAI,LJZ,Yu,YuR,Chu30820,Kri,KriR} state that their proofs were produced with substantial help from AI systems. The proofs of
\cite{OAI,Yu,YuR,Chu30820,Kri,KriR} come with Lean formalisations; \cite{LJZ} states that its proof was checked in Lean but
links no code, and an independent Lean proof of $\mu(\log r)=2$ is \cite{RLog}, an AI-generated repository that, according
to its documentation, has not been reviewed by human experts. We say below exactly what we use from these sources.

\subsection*{The method and what is new}
Suppose that \eqref{eq:main} fails along a sequence of pairs. Following Yu \cite{YuR}, we pass to a subsequence along which
the normalised valuations $v_\ell(q)\log\ell/\lceil\log\Ht(p,q)\rceil$ ($\ell\in D$) and
$v_\ell(p-q\log_\ell r)\log\ell/\lceil\log\Ht(p,q)\rceil$ ($\ell\in P$) converge, and we feed $m$ of the pairs into the
moving-centre interpolation matrix of Liu, Jiang and Zhang, with multiplicative centres $R^j$ (for the normalised number $R$ below) and additive centres
$jp_i/q_i$, as in \cite{Kri,KriR}. The cleared determinant is a nonzero integer, and we bound it at every relevant place:
\begin{itemize}
\item at $\ell\in D$ by the arithmetic of \cite{KriR} (Yu's denominator decomposition with the twist by $r^{jh}$);
\item at $\ell\in P$ by a new $\ell$-adic analytic bound (Proposition~\ref{prop:padic});
\item at $\infty$ by Hadamard's inequality (Lemma~\ref{lem:hadamard}).
\end{itemize}
The product formula then gives a contradiction in Yu's parameter regime.

The new ingredient is Proposition~\ref{prop:padic}. After replacing $r$ by $R=r^N$ with $R\equiv1$ modulo $\ell$ (modulo
$8$ if $\ell=2$), the identity $e^{z_j}=r^j(1+t)$ behind the archimedean bound of \cite{LJZ,Kri} has an exact
$\ell$-adic counterpart: $\exp_\ell(hz_j(t))=R^{jh}(1+t)^h$ coefficientwise, with $z_j(t)=j\log_\ell R+\log(1+t)$.
All $K$ points $j\log_\ell R$ lie in the disc $|z|_\ell\le|\log_\ell R|_\ell$, however large $K$ is, so the $\ell$-adic bound has
no radius cost, and the ultrametric inequality removes the counting factors. The collision constant is
$\kappa_\ell/2$ with $\kappa_\ell=(v_\ell(R-1)-1/(\ell-1))\log\ell$. The archimedean place, which carries the analytic
bound in \cite{OAI,LJZ}, needs only Hadamard's inequality here, and the archimedean size of the centres $jp_i/q_i$ is
absorbed by the weights $\lceil\log\Ht(p_i,q_i)\rceil$; so no window condition on $p/q$ is needed in
Theorem~\ref{thm:main}. Heuristically, Theorem~\ref{thm:main} is the argument of Liu, Jiang and Zhang with the roles of
the places exchanged (Remark~\ref{rem:swap}). Theorem~\ref{thm:mixed} uses in addition the archimedean analytic bound of
\cite{Kri}.

\subsection*{Status of the proof}
The text below is a complete proof of the results stated above, except for the following inputs, which we quote: the
interpolation theorem of Liu, Jiang and Zhang (Theorem~\ref{thm:interp}); the truncation lemma and the counting lemma
(Lemmas~\ref{lem:trunc} and~\ref{lem:count}, from \cite{Kri} and \cite{Yu}); the archimedean analytic bound and the
parameter lemma of \cite{Kri} (Proposition~\ref{prop:arch} and Lemma~\ref{lem:params}); the row decomposition and the
arithmetic bound of \cite{KriR} (Proposition~\ref{prop:denom}); and standard facts on the $\ell$-adic exponential and
logarithm \cite{Rob00,Kob84}. The proofs of the quoted results use the approximations only through the properties stated
after each citation, so they apply here verbatim; the archimedean bound is used in a variant with a window, whose
one-line change we spell out (Proposition~\ref{prop:arch}). Theorem~\ref{thm:main} and Corollary~\ref{cor:mu} do not use
the archimedean analytic bound. Theorem~\ref{thm:interp} is proved in Lean, with the standard axioms only, in the library
\cite{RLog}, and the other quoted results are formally verified, in the form used in \cite{Kri} and \cite{KriR}, in the Lean
developments accompanying those papers; the formal proof of Theorem~\ref{thm:interp} is kernel-checked but has not been
read by a human expert. For a single prime ($D=\varnothing$, $P=\{\ell\}$), Theorems~\ref{thm:main} and~\ref{thm:mixed},
Corollary~\ref{cor:roth} and the sharpness of the exponent in Theorem~\ref{thm:main} are formally verified in Lean,
including the new $\ell$-adic analytic bound (Section~\ref{sec:lean}). The cases with several primes or with
$D\ne\varnothing$ have not been formalised.

We searched for earlier proofs of these statements on arXiv, on the Hexagon preprint server (hexagonmath.org), on
GitHub and on Zenodo on 5~December~2026, and found none; we did not search MathSciNet.

\subsection*{Organisation}
Section~\ref{sec:padic} collects the $\ell$-adic preliminaries. Section~\ref{sec:setup} recalls the interpolation theorem,
the matrix and the arithmetic at the denominator primes. Section~\ref{sec:analytic} proves the $\ell$-adic analytic bound,
and Section~\ref{sec:mprime} proves Theorem~\ref{thm:main} and Corollary~\ref{cor:mu}. Section~\ref{sec:mixed} proves
Theorem~\ref{thm:mixed}, Corollaries~\ref{cor:roth} and~\ref{cor:conv} and Theorem~\ref{thm:linear}, and
Section~\ref{sec:sharp} proves sharpness. Section~\ref{sec:targets} discusses the numerator half and the $\ell$-adic
targets, Section~\ref{sec:numerics} reports numerical tests, and Section~\ref{sec:lean} concerns formal verification.
\section{\texorpdfstring{$\ell$}{l}-adic preliminaries}\label{sec:padic}

Throughout, $\ell$ is a prime.

\subsection{Factorials}
\begin{lemma}\label{lem:legendre}
For every integer $n\ge1$, $v_\ell(n!)\le(n-1)/(\ell-1)$ and $v_\ell(n)\le(n-1)/(\ell-1)$.
\end{lemma}

\begin{proof}
By Legendre's formula $v_\ell(n!)=(n-s_\ell(n))/(\ell-1)$, where $s_\ell(n)\ge1$ is the sum of the base-$\ell$ digits of $n$.
For the second bound put $k=v_\ell(n)$; then $n\ge\ell^k=1+(\ell-1)(1+\ell+\dots+\ell^{k-1})\ge1+(\ell-1)k$.
\end{proof}

\subsection{The exponential and the logarithm}
Put $\Dl=\{x\in\QQ_\ell:v_\ell(x)>1/(\ell-1)\}$; this is $\ell\ZZ_\ell$ for odd $\ell$ and $4\ZZ_2$ for $\ell=2$. The
following facts are standard \cite[Ch.~5, \S4]{Rob00}, \cite[Ch.~IV, \S1]{Kob84}.
\begin{enumerate}
\item[(a)] The series $\exp_\ell(x)=\sum_{n\ge0}x^n/n!$ converges on $\Dl$; indeed $v_\ell(x^n/n!)\ge
n\bigl(v_\ell(x)-1/(\ell-1)\bigr)$ by Lemma~\ref{lem:legendre}.
\item[(b)] $\exp_\ell(x+y)=\exp_\ell(x)\exp_\ell(y)$ for $x,y\in\Dl$.
\item[(c)] The series $\log_\ell(1+x)=\sum_{k\ge1}(-1)^{k-1}x^k/k$ converges for $v_\ell(x)>0$, and
$\log_\ell((1+x)(1+y))=\log_\ell(1+x)+\log_\ell(1+y)$.
\item[(d)] $\exp_\ell$ and $\log_\ell$ are mutually inverse isometries between $\Dl$ and $1+\Dl$. In particular
$v_\ell(\log_\ell(1+x))=v_\ell(x)$ for $x\in\Dl$, and $\log_\ell$ is injective on $1+\Dl$.
\end{enumerate}

For $u\in\ZZ_\ell^\times$ put $\log_\ell u=\log_\ell(u^N)/N$ for any integer $N\ge1$ with $u^N\in1+\Dl$ (the
\emph{Iwasawa logarithm}). By (c), $\log_\ell(u^{NN'})=N'\log_\ell(u^N)$, so the definition does not depend on $N$, and
$\log_\ell$ is a homomorphism $\ZZ_\ell^\times\to\QQ_\ell$. Let $r=r_1/r_2$ with coprime positive integers, $r\ne1$ and
$\ell\nmid r_1r_2$. If $\ell$ is odd, $N=\ell-1$ is admissible since $r^{\ell-1}\equiv1\pmod\ell$; if $\ell=2$, $N=2$ is
admissible since odd squares are $\equiv1\pmod8$. Hence, by (d),
\[
\xi_\ell:=\log_\ell r\in\Dl,\qquad\xi_\ell\ne0,
\]
the second because $r^N\ne1$ and $\log_\ell$ is injective on $1+\Dl$. We extend $\log_\ell$ to $\QQ_\ell^\times$ by
$\log_\ell\ell=0$; since $(-1)^2=1$, already $\log_\ell(-1)=0$.

\subsection{The normalisation}\label{sec:normal}
Let $P$ be a finite set of primes with $\ell\nmid r_1r_2$ for $\ell\in P$. Put
\[
N_P=\operatorname{lcm}\bigl(\{\ell-1:\ell\in P\text{ odd}\}\cup\{2:2\in P\}\bigr)\qquad(N_\varnothing=1),
\]
and $R=r^{N_P}=R_1/R_2$ with $R_k=r_k^{N_P}$, which are coprime. Then $R\ne1$, $\ell\nmid R_1R_2$ for $\ell\in P$, and
\[
\Xi:=\log R=N_P\,\xi,\qquad\Xi_\ell:=\log_\ell R=N_P\,\xi_\ell\quad(\ell\in P).
\]
For odd $\ell\in P$ we have $R\in1+\ell\ZZ_\ell$, and if $2\in P$ then $N_P$ is even and $R\in1+8\ZZ_2$. In both cases
$R-1\in\Dl$, so by (d)
\begin{equation}\label{eq:lambda}
\lambda_\ell:=v_\ell(\Xi_\ell)=v_\ell(R-1)\ge1\quad(\ge3\text{ if }\ell=2),\qquad\exp_\ell(\Xi_\ell)=R,
\end{equation}
and we put
\begin{equation}\label{eq:kappa}
\kappa_\ell:=\Bigl(\lambda_\ell-\frac1{\ell-1}\Bigr)\log\ell>0;
\end{equation}
indeed $\kappa_\ell\ge\frac12\log3$ for odd $\ell$ and $\kappa_2\ge2\log2$. For all integers $j$ we have
$|j\Xi_\ell|_\ell\le\ell^{-\lambda_\ell}$, so the points $j\Xi_\ell$, $0\le j<K$, lie in one disc of radius
$\ell^{-\lambda_\ell}$ contained in $\Dl$, however large $K$ is; and $\exp_\ell(hj\Xi_\ell)=R^{hj}$ for $h,j\in\NN$ by (b).

\subsection{A formal identity}
Let $L(t)=\log(1+t)=\sum_{n\ge1}(-1)^{n-1}t^n/n\in t\QQ[[t]]$. For a power series $f$ we write $[t^e]f$ for its
coefficient of $t^e$.

\begin{lemma}\label{lem:formal}
Let $a\in\Dl$ and $h,k\in\NN$, and put $z(t)=a+L(t)\in\QQ_\ell[[t]]$. Let $c_d=h^{d-k}/(d-k)!$ for $d\ge k$ and $c_d=0$ for
$d<k$. Then for every $e\ge0$ the series $\sum_dc_d\,[t^e]z(t)^d$ converges in $\QQ_\ell$, and
\begin{equation}\label{eq:formal}
\sum_{d\ge0}c_d\,[t^e]z(t)^d=[t^e]\Bigl(\exp_\ell(ha)\,(1+t)^h\,z(t)^k\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Since $L$ has order $1$ in $t$, $[t^e]z^n=\sum_{i\le\min(n,e)}\binom ni a^{n-i}[t^e]L^i$ is a finite sum. First let $k=0$.
Interchanging the finite sum over $i\le e$ with the sum over $n$,
\[
\sum_{n\ge0}\frac{h^n}{n!}[t^e]z^n=\sum_{i\le e}\bigl([t^e]L^i\bigr)\frac{h^i}{i!}\sum_{n\ge i}\frac{(ha)^{n-i}}{(n-i)!}
=\exp_\ell(ha)\,[t^e]\sum_{i\le e}\frac{(hL)^i}{i!};
\]
the inner series converge because $ha\in\Dl$, and a finite sum of convergent series may be rearranged. The last factor
is $[t^e]\exp(hL(t))=[t^e](1+t)^h$, by the identity $\exp(h\log(1+t))=(1+t)^h$ in $\QQ[[t]]$. For general $k$, the
coefficient $[t^e]z^{n+k}=\sum_{e'\le e}[t^{e-e'}]z^k\cdot[t^{e'}]z^n$ is a finite convolution, and summing the case
$k=0$ against it gives \eqref{eq:formal}.
\end{proof}

\begin{corollary}\label{cor:formal}
Let $\ell\in P$ and $j,h,k\in\NN$, and put $z_j(t)=j\Xi_\ell+L(t)$. Then, coefficientwise in $\QQ_\ell[[t]]$,
\[
R^{jh}(1+t)^hz_j(t)^k=\sum_{d\ge k}\frac{h^{d-k}}{(d-k)!}\,z_j(t)^d.
\]
\end{corollary}

\begin{proof}
Lemma~\ref{lem:formal} with $a=j\Xi_\ell\in\Dl$, and $\exp_\ell(hj\Xi_\ell)=R^{jh}$.
\end{proof}

This is the $\ell$-adic form of the identity $e^{z_j(t)}=r^j(1+t)$, with $z_j(t)=j\log r+\log(1+t)$, which drives the
archimedean analytic bound of \cite{LJZ,Kri}.

\subsection{Coefficient bounds}
\begin{lemma}\label{lem:coef}
\begin{enumerate}
\item[(i)] For $e,i\ge0$, $[t^e]L(t)^i=i!\,s(e,i)/e!$, where $s(e,i)\in\ZZ$ is a Stirling number of the first kind
(defined by $L^i/i!=\sum_es(e,i)t^e/e!$); it vanishes for $i>e$. Hence $|[t^e]L^i|_\ell\le\ell^{e/(\ell-1)}$.
\item[(ii)] Let $a\in\QQ_\ell$ with $|a|_\ell\le\ell^{-\lambda}$, $\lambda\ge0$, and $z=a+L$. Then for all $d,e\ge0$
\[
|[t^e]z(t)^d|_\ell\le\ell^{-\lambda(d-e)+e/(\ell-1)}.
\]
\item[(iii)] Let $T_1,\dots,T_m\ge1$ be integers, $\phi_i=-\sum_{n\ge T_i}(-1)^{n-1}t^n/n$, and $\gamma\in\NN^m$. Then
$[t^k]\prod_i\phi_i^{\gamma_i}=0$ unless $\sum_i\gamma_iT_i\le k$, and $|[t^k]\prod_i\phi_i^{\gamma_i}|_\ell\le\ell^{k/(\ell-1)}$.
\item[(iv)] For $h\in\ZZ$ and $d\ge k\ge0$, $|h^{d-k}/(d-k)!|_\ell\le\ell^{d/(\ell-1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The formula is the definition of $s(e,i)$, and $|[t^e]L^i|_\ell\le|1/e!|_\ell\le\ell^{e/(\ell-1)}$ by
Lemma~\ref{lem:legendre}. (ii) By the expansion in the proof of Lemma~\ref{lem:formal} and (i), each term has absolute
value at most $|a|_\ell^{d-i}\ell^{e/(\ell-1)}$ with $i\le\min(d,e)$. If $d\ge e$ then $|a|_\ell^{d-i}\le\ell^{-\lambda(d-e)}$; if
$d<e$ then $|a|_\ell^{d-i}\le1\le\ell^{\lambda(e-d)}$. (iii) Each term of the coefficient is a product of reciprocals
$\pm1/n_\mu$ with $n_\mu\ge T_{i(\mu)}$ and $\sum_\mu n_\mu=k$, which forces $\sum_i\gamma_iT_i\le k$; and
$v_\ell(\prod_\mu n_\mu)\le\sum_\mu(n_\mu-1)/(\ell-1)\le k/(\ell-1)$ by Lemma~\ref{lem:legendre}. (iv) $|h|_\ell\le1$ and
Lemma~\ref{lem:legendre}.
\end{proof}
\section{Interpolation, the matrix and the denominator primes}\label{sec:setup}

We use multi-index notation: for $\alpha,\beta\in\NN^m$ and $w\in\RR^m$, $w\cdot\alpha=\sum_iw_i\alpha_i$,
$|\alpha|=\sum_i\alpha_i$, $\beta\le\alpha$ means $\beta_i\le\alpha_i$ for all $i$, $X^\alpha=\prod_iX_i^{\alpha_i}$,
$q^\alpha=\prod_iq_i^{\alpha_i}$ and $\binom\alpha\beta=\prod_i\binom{\alpha_i}{\beta_i}$. We use $0^0=1$.

\subsection{Moving-centre interpolation}
Let $m\ge1$. For positive rationals $W=(w_0,w_1,\dots,w_m)$ let $\cP_W(H)$ be the space of complex polynomials in
$Y,X_1,\dots,X_m$ spanned by the monomials $Y^hX^\alpha$ with $w_0h+w\cdot\alpha\le H$, where $w=(w_1,\dots,w_m)$.
For positive rationals $V=(v_0,v_1,\dots,v_m)$ let $\cJ_V(H)$ be the quotient of $\CC[[t,u_1,\dots,u_m]]$ by the
ideal of series all of whose monomials $t^su^\beta$ satisfy $v_0s+\sum_iv_i\beta_i\ge H$.

\begin{theorem}[Liu--Jiang--Zhang {\cite[Cor.~4]{LJZ}}]\label{thm:interp}
Let $m,K\ge1$ be integers and $w_0,v_0,\theta$ positive rationals with
\begin{equation}\label{eq:interp-hyp}
\theta<1,\qquad K\frac{w_0}{v_0}\theta^m<1.
\end{equation}
There are successive lower thresholds for positive rationals $w_1,\dots,w_m$, the $i$-th depending only on
$(m,K,w_0,v_0,\theta)$ and $w_1,\dots,w_{i-1}$, with the following property. Put $W=(w_0,w_1,\dots,w_m)$ and
$V=(v_0,w_1/\theta,\dots,w_m/\theta)$. There is an integer $Z_0\ge1$, depending only on $m$, $K$, $W$ and $V$, such that
for all pairwise distinct $y_0,\dots,y_{K-1}\in\CC^\times$ and all $\zeta_{ji}\in\CC$ $(0\le j<K$, $1\le i\le m)$ the map
\begin{gather*}
\cP_W(H)\to\bigoplus_{j=0}^{K-1}\cJ_V(H),\\
f\mapsto\Bigl(f\bigl(y_j(1+t),\ \zeta_{j1}+u_1+\log(1+t),\ \dots,\ \zeta_{jm}+u_m+\log(1+t)\bigr)\Bigr)_{j<K}
\end{gather*}
is surjective for every $H=nZ_0$ with $n\ge n_0$, where $n_0$ may depend on the $y_j$ and $\zeta_{ji}$.
\end{theorem}

This is the form used in \cite{Kri,KriR}; it is proved in Lean in \cite{RLog}. The weight thresholds do not depend on the
centres, and no condition is imposed on the $\zeta_{ji}$: they may be arbitrarily large, and they need not be distinct.
Both facts are used below.

\subsection{Data and the matrix}\label{sec:matrix}
Let $R=R_1/R_2\in\QQ_{>0}\setminus\{1\}$ with coprime positive integers $R_1,R_2$ (later $R$ is the normalised number of
Section~\ref{sec:normal}). Fix integers $m,K\ge1$ and positive rationals $w_0,v_0,\theta,F$ satisfying
\eqref{eq:interp-hyp} and $F>2/\theta$. Fix positive integers $w_1,\dots,w_m$ (the weights) and pairs
$(p_i,q_i)\in\ZZ\times\ZZ_{\ge1}$, $1\le i\le m$. Put $w_*=\min_iw_i$ and truncate the logarithm:
\begin{gather*}
T_i=\Bigl\lceil\frac{Fw_i}{v_0}\Bigr\rceil,\qquad G_i(t)=\sum_{1\le k<T_i}\frac{(-1)^{k-1}}kt^k,\\
L_i=\operatorname{lcm}(1,\dots,T_i-1),\qquad D_H=\prod_{i=1}^mL_i^{\lfloor H/w_i\rfloor},
\end{gather*}
with $L_i=1$ if $T_i=1$.
The columns are indexed by $\sigma=(h,\alpha)$ with $w_0h+w\cdot\alpha\le H$, the rows by $\rho=(j,s,\beta)$ with $0\le j<K$
and $v_0s+(w\cdot\beta)/\theta<H$, and the entries are
\begin{equation}\label{eq:entry}
\cM_H(\rho,\sigma)=[t^su^\beta]\ R^{jh}(1+t)^h\prod_{i=1}^m\Bigl(j\frac{p_i}{q_i}+G_i(t)+u_i\Bigr)^{\alpha_i}\in\QQ.
\end{equation}
Let $M$ be the number of rows. Note that $s<H/v_0$ for every row. For a choice of $M$ columns we write $\Delta_H$ for the
determinant of the corresponding $M\times M$ submatrix, and we put
\[
\wbar=\frac1{MH}\sum_\rho w\cdot\beta_\rho,\qquad N_A(H)=\#\{a\in\NN^m:\ w\cdot a\le AH\}\quad(0<A<1).
\]

\begin{lemma}[{\cite[Lemma~2.2]{Kri}}]\label{lem:trunc}
Suppose that $w_i$ exceeds the $i$-th threshold of Theorem~\ref{thm:interp} for $i=1,\dots,m$, and let $H=nZ_0$ with
$n\ge n_0$, where $Z_0$ and $n_0$ are as in Theorem~\ref{thm:interp} for $y_j=R^j$ and $\zeta_{ji}=jp_i/q_i$. Then
$\cM_H$ has rank $M$.
\end{lemma}

Indeed $\cM_H$ is the matrix of the map $f\mapsto\bigl(f(R^j(1+t),\,jp_1/q_1+G_1+u_1,\dots)\bigr)_{j<K}$ from $\cP_W(H)$ to
$\bigoplus_j\cJ_V(H)$ in the monomial bases, and \cite[Lemma~2.2]{Kri} shows that this map is surjective. Its proof uses
only that the $y_j=R^j$ are distinct and nonzero, that $F>2/\theta$, and that $t^{T_i}$ divides $G_i-\log(1+t)$; so it applies to
arbitrary integers $p_i$ and $q_i\ge1$ (as noted in \cite[\S2]{KriR}) and, since it uses the weights only through the
thresholds and $F>2/\theta$, to arbitrary weights above the thresholds. We call these $H$
\emph{admissible}. For admissible $H$ we may choose $M$ columns with $\Delta_H\ne0$.

\begin{lemma}[{\cite[Lemma~2.2]{Yu}}]\label{lem:count}
As $H\to\infty$ with all other data fixed,
\[
M\sim\frac{K\theta^mH^{m+1}}{(m+1)!\,v_0\prod_iw_i},\qquad N_A(H)\sim\frac{(AH)^m}{m!\prod_iw_i},
\]
and $0\le\wbar\le\theta$ for every $H$.
\end{lemma}

The row and column sets depend on the data only through the weights, and Lemma~\ref{lem:count} holds for arbitrary
positive weights (Riemann sums for two simplices).

\subsection{The cleared matrix}
Multiply column $\sigma=(h,\alpha)$ of $\cM_H$ by $R_2^{(K-1)h}q^\alpha$ and row $\rho=(j,s,\beta)$ by $D_Hq^{-\beta}$, and call
the result $\widetilde\cM_H$. As in \cite[(3.1)]{KriR},
\begin{equation}\label{eq:cleared}
\widetilde\cM_H(\rho,\sigma)=D_H\,R_1^{jh}R_2^{(K-1-j)h}\binom\alpha\beta\,[t^s]\,(1+t)^h\prod_{i=1}^m
\bigl(jp_i+q_iG_i(t)\bigr)^{\alpha_i-\beta_i},
\end{equation}
with the convention that the entry is $0$ if $\beta\not\le\alpha$. Since $L_iG_i\in\ZZ[t]$ and $\alpha_i-\beta_i\le\lfloor
H/w_i\rfloor$, the entries are integers. For a choice of $M$ columns, the corresponding minor of $\widetilde\cM_H$ is
\begin{equation}\label{eq:detcleared}
\det\widetilde\cM_H=D_H^M\prod_\sigma R_2^{(K-1)h_\sigma}q^{\alpha_\sigma}\prod_\rho q^{-\beta_\rho}\cdot\Delta_H\in\ZZ,
\end{equation}
which is nonzero if $\Delta_H\ne0$. We always use the same $M$ columns for $\Delta_H$ and $\det\widetilde\cM_H$, at every
place. Recall $\log\operatorname{lcm}(1,\dots,n)\le\Lambda n$ with $\Lambda=4\log2$ \cite{Han72}; hence
\begin{equation}\label{eq:DH}
\log D_H\le\sum_i\frac H{w_i}\Lambda(T_i-1)<\frac{H\Lambda Fm}{v_0}.
\end{equation}

\subsection{The denominator primes}
The following bound is the one-prime step of the arithmetic lower bound of \cite{KriR}.

\begin{proposition}[{\cite[Lemma~3.1 and proof of Prop.~3.2]{KriR}}]\label{prop:denom}
Let $\ell$ be a prime and $0<l\le u$ real numbers with
\begin{equation}\label{eq:box}
l\,w_i\le v_\ell(q_i)\log\ell\le u\,w_i\qquad(1\le i\le m).
\end{equation}
Let $0<A,\eta<1$, and suppose that
\begin{equation}\label{eq:labelcap}
K\bigl(1+\lfloor H/w_0\rfloor\bigr)N_A(H)\le\eta M.
\end{equation}
Then for every choice of $M$ columns with $\Delta_H\ne0$,
\begin{equation}\label{eq:denom}
\frac{\log|\det\widetilde\cM_H|_\ell}{MH}\le-\bigl(A(1-\eta)\,l-u\,\wbar\bigr).
\end{equation}
\end{proposition}

In outline: by \cite[Lemma~3.1]{KriR}, every row $\rho=(j,s,\beta)$ of $\widetilde\cM_H$ is an integer combination of fixed
integer vectors $v_{j',a,k}$, indexed by labels $(j',a,k)$ with $j'<K$, $w\cdot a\le H$, $k\le H/w_0$, with
coefficients divisible by $\ell^{e(a)-e(\beta)}$, where $\ell^{e(a)}$ is the exact power of $\ell$ dividing $q^a$; the twist
$R_1^{jh}R_2^{(K-1-j)h}$ sits in the vectors. Yu's divisibility lemma \cite[Lemma~3.1]{Yu}, \cite[Lemma~3.2]{Kri} then
gives $\ell^{k_\ell}\mid\det\widetilde\cM_H$ with $k_\ell=\max\{0,(M-\#\{\text{labels with }w\cdot a\le AH\})\lceil
lAH/\log\ell\rceil-\sum_\rho e(\beta_\rho)\}$, because $e(a)\log\ell\ge l\,w\cdot a$ by \eqref{eq:box}. By \eqref{eq:labelcap} the number of low labels is
at most $\eta M$, and $\sum_\rho e(\beta_\rho)\log\ell\le u\sum_\rho w\cdot\beta_\rho=uMH\wbar$ by \eqref{eq:box}. This gives
\eqref{eq:denom}. The proof in \cite{KriR} uses the pairs only through \eqref{eq:box}; it does not use the size of $p_i$, the
relation between $w_i$ and $q_i$, or coprimality.
\section{The \texorpdfstring{$\ell$}{l}-adic analytic bound}\label{sec:analytic}

In this section $\ell\in P$, $R=r^{N_P}$ is the normalised number of Section~\ref{sec:normal}, and we write
$\lambda=\lambda_\ell$ and $\kappa=\kappa_\ell$ (see \eqref{eq:lambda} and \eqref{eq:kappa}). The data
$m,K,w_0,v_0,\theta,F$, the weights $w_i$ and the matrix $\cM_H$ are as in Section~\ref{sec:matrix}, with this $R$; the
weights are arbitrary positive integers, not necessarily related to the pairs. We assume
\[
\ell\nmid q_i\qquad(1\le i\le m),
\]
put $n_i=v_\ell(p_i-q_i\Xi_\ell)\in\NN\cup\{\infty\}$, and let $\nu\ge0$ satisfy $n_i\log\ell\ge\nu w_i$ for all $i$. If
$n_i=\infty$, that is $p_i=q_i\Xi_\ell$, the condition holds for every $\nu\ge0$ and $\ell^{-n_i}=0$ below; this case is used in
Lemma~\ref{lem:irr}.

\begin{proposition}\label{prop:padic}
For all $0<A,\eta<1$, every $H$ and every choice of $M$ columns,
\begin{equation}\label{eq:padic}
\frac{\log|\Delta_H|_\ell}{MH}\le E_\ell+\max\Bigl\{-\frac\kappa2\,\frac{\eta^2M}{HN_A(H)}+\frac\kappa{2H},\
-\nu\bigl(A(1-\eta)-\wbar\bigr)\Bigr\},
\end{equation}
where
\[
E_\ell=\frac\nu F+\Bigl(\lambda+\frac2{\ell-1}\Bigr)\frac{\log\ell}{v_0}.
\]
\end{proposition}

(If $\Delta_H=0$ there is nothing to prove.) The bound has the same shape as the archimedean bound
\cite[Prop.~4.1]{Kri} (Proposition~\ref{prop:arch} below), with the collision constant $\kappa/2$ in place of $(\log2)/4$ and
without the radius term and the counting term $\varrho_H$.

\begin{proof}
\emph{Step 1: translation.} Put $z_j(t)=j\Xi_\ell+L(t)$, $\varepsilon_{ji}=j(p_i/q_i-\Xi_\ell)\in\QQ_\ell$ and
$\phi_i=G_i-L$, all in $\QQ_\ell[[t]]$. Then, exactly,
\[
j\frac{p_i}{q_i}+G_i(t)+u_i=z_j(t)+U_i,\qquad U_i=u_i+\varepsilon_{ji}+\phi_i(t).
\]
Fix a column $\sigma=(h,\alpha)$. Expanding $\prod_i(z_j+U_i)^{\alpha_i}=\sum_{a\le\alpha}\binom\alpha az_j^{|\alpha|-|a|}U^a$ (a
polynomial identity), we get in $\QQ_\ell[[t]][u]$
\begin{gather*}
\cM_H(\rho,\sigma)=\sum_{a\le\alpha}[t^s]\bigl(F_{a,\sigma,j}(t)\,[u^\beta]U^a\bigr),\\
F_{a,\sigma,j}(t)=\binom\alpha a\,R^{jh}(1+t)^hz_j(t)^{|\alpha|-|a|}.
\end{gather*}
Next $[u^\beta]U^a=\binom a\beta\prod_i(\varepsilon_{ji}+\phi_i)^{a_i-\beta_i}$. Expanding binomially in $\gamma\le a-\beta$ and
taking $[t^s]$,
\begin{equation}\label{eq:transl}
\cM_H(\rho,\sigma)=\sum_{\substack{a\ge\beta\\w\cdot a\le H}}\ \sum_{\gamma\le a-\beta}\ \sum_{k\le s}\chi_{\rho;a,\gamma,k}\,
[t^{s-k}]F_{a,\sigma,j}(t),
\end{equation}
where
\[
\chi_{\rho;a,\gamma,k}=\binom a\beta\binom{a-\beta}\gamma\prod_i\varepsilon_{ji}^{a_i-\beta_i-\gamma_i}\cdot[t^k]\prod_i
\phi_i^{\gamma_i}.
\]
Here we used that $F_{a,\sigma,j}=0$ unless $a\le\alpha$, and then $w\cdot a\le w\cdot\alpha\le H$. The scalars $\chi$ do not
depend on $\sigma$. So each row of $\cM_H$ is a finite $\QQ_\ell$-linear combination of \emph{test rows}
\[
\mathbf r_{j,a,e}=\bigl([t^e]F_{a,\sigma,j}(t)\bigr)_\sigma,\qquad a\ge\beta,\quad w\cdot a\le H,\quad e\le s<H/v_0.
\]
By Corollary~\ref{cor:formal} with $k=|\alpha|-|a|$, and Lemma~\ref{lem:formal} for the convergence,
\begin{equation}\label{eq:testexp}
[t^e]F_{a,\sigma,j}=\sum_{d\ge0}c_{a,d,\sigma}\,\psi_{j,e,d},\qquad\psi_{j,e,d}=[t^e]z_j(t)^d,
\end{equation}
where $c_{a,d,\sigma}=\binom\alpha a h^{d-k}/(d-k)!$ for $d\ge k$ and $c_{a,d,\sigma}=0$ for $d<k$.
The coefficient $c_{a,d,\sigma}$ depends on $(a,d,\sigma)$ but not on $j$. This is the $\ell$-adic counterpart of the
function $\binom\alpha ae^{hz}z^{|\alpha|-|a|}$ of the archimedean proof, whose $\ell$-adic disc of convergence
$|z|_\ell<\ell^{-1/(\ell-1)}$ does not depend on $h$, because $|h|_\ell\le1$.

\emph{Step 2: the scalars $\chi$.} Since $\ell\nmid q_i$,
$|\varepsilon_{ji}|_\ell=|j|_\ell|p_i-q_i\Xi_\ell|_\ell/|q_i|_\ell\le\ell^{-n_i}\le e^{-\nu w_i}$; also $|\varepsilon_{ji}|_\ell\le1$,
since $p_i/q_i$ and $\Xi_\ell$ lie in $\ZZ_\ell$. The binomial coefficients are integers. By Lemma~\ref{lem:coef}(iii),
$\chi\ne0$ forces $\sum_i\gamma_iT_i\le k\le s<H/v_0$, and with $T_i\ge Fw_i/v_0$ this gives $w\cdot\gamma<H/F$. Also
$|[t^k]\prod_i\phi_i^{\gamma_i}|_\ell\le\ell^{k/(\ell-1)}\le\exp(H\log\ell/((\ell-1)v_0))$. Hence
\begin{align}
\log|\chi_{\rho;a,\gamma,k}|_\ell&\le-\nu\,w\cdot(a-\beta-\gamma)+\frac{H\log\ell}{(\ell-1)v_0}\notag\\
&\le-\nu\,w\cdot(a-\beta)+H\Bigl(\frac\nu F+\frac{\log\ell}{(\ell-1)v_0}\Bigr),\label{eq:chi}
\end{align}
and, dropping the gain,
\begin{equation}\label{eq:chi0}
\log|\chi_{\rho;a,\gamma,k}|_\ell\le\frac{H\log\ell}{(\ell-1)v_0}.
\end{equation}

\emph{Step 3: test determinants.} Fix, for every row $\rho$, a choice $(a_\rho,\gamma_\rho,k_\rho)$ of indices in
\eqref{eq:transl}, put $e_\rho=s_\rho-k_\rho<H/v_0$, and let $\mathsf T$ be the $M\times M$ matrix whose row $\rho$ is the test row
$\mathbf r_{j_\rho,a_\rho,e_\rho}$ restricted to the chosen columns.

By Lemma~\ref{lem:coef}(ii), applied with $a=j\Xi_\ell$ and $|j\Xi_\ell|_\ell\le\ell^{-\lambda}$, and Lemma~\ref{lem:coef}(iv),
\begin{equation}\label{eq:term}
|c_{a,d,\sigma}\,\psi_{j,e,d}|_\ell\le\ell^{d/(\ell-1)}\ell^{-\lambda(d-e)+e/(\ell-1)}
=\exp\Bigl(-\kappa d+e\Bigl(\lambda+\frac1{\ell-1}\Bigr)\log\ell\Bigr),
\end{equation}
which tends to $0$ as $d\to\infty$, since $\kappa>0$. Row $\rho$ of $\mathsf T$ is the convergent series
$\sum_d\psi_{\rho,d}\,\mathbf c_{a_\rho,d}$ in $\QQ_\ell^M$, where $\mathbf c_{a,d}=(c_{a,d,\sigma})_\sigma$ and
$\psi_{\rho,d}=\psi_{j_\rho,e_\rho,d}$. Since the determinant is multilinear and continuous,
\[
\det\mathsf T=\sum_{(d_\rho)\in\NN^M}\Bigl(\prod_\rho\psi_{\rho,d_\rho}\Bigr)\det\bigl(\mathbf c_{a_\rho,d_\rho}\bigr)_\rho.
\]
Bounding $\det(\mathbf c_{a_\rho,d_\rho})_\rho$ by the largest product of entries over the permutations, \eqref{eq:term} shows
that the term of index $(d_\rho)$ has absolute value at most
$\exp\bigl(-\kappa\sum_\rho d_\rho+\sum_\rho e_\rho(\lambda+1/(\ell-1))\log\ell\bigr)$. These bounds tend to $0$, and there are
finitely many tuples with a given $\sum_\rho d_\rho$, so the family is summable; in a non-archimedean field the absolute value
of the sum of a summable family is at most the supremum of the absolute values of its terms.

The row $\mathbf c_{a,d}$ depends only on $(a,d)$. So a tuple in which two rows have the same pair $(a_\rho,d_\rho)$
contributes $0$. In a surviving tuple, the $n_a$ rows with $a_\rho=a$ carry distinct $d_\rho\ge0$, so
$\sum_\rho d_\rho\ge\sum_a\binom{n_a}2$. With $e_\rho<H/v_0$ we obtain
\begin{equation}\label{eq:collision}
\log|\det\mathsf T|_\ell\le-\kappa\sum_a\binom{n_a}2+MH\Bigl(\lambda+\frac1{\ell-1}\Bigr)\frac{\log\ell}{v_0}.
\end{equation}
Since $-\kappa d\le0$, we also have the unconditional bound $\log|\det\mathsf T|_\ell\le MH(\lambda+1/(\ell-1))\log\ell/v_0$.

\emph{Step 4: dichotomy.} By \eqref{eq:transl} and multilinearity in the rows, $\Delta_H=\sum\bigl(\prod_\rho\chi_\rho\bigr)\det\mathsf T$
over the finitely many choices of $(a_\rho,\gamma_\rho,k_\rho)_\rho$, where $\chi_\rho=\chi_{\rho;a_\rho,\gamma_\rho,k_\rho}$. By the
ultrametric inequality, $|\Delta_H|_\ell$ is at most the maximum over the choices of $|\prod_\rho\chi_\rho|_\ell\,|\det\mathsf T|_\ell$;
there is no counting factor. Fix a choice.

\emph{Case 1: at least $\eta M$ rows have $w\cdot a_\rho\le AH$.} These $a_\rho$ lie in a set of $N_A(H)$ elements. Let $X$ be
the number of such rows, so $\eta M\le X\le M$. By the Cauchy--Schwarz inequality,
\[
\sum_a\binom{n_a}2\ge\sum_{w\cdot a\le AH}\frac{n_a^2-n_a}2\ge\frac12\Bigl(\frac{X^2}{N_A(H)}-X\Bigr)\ge
\frac12\Bigl(\frac{(\eta M)^2}{N_A(H)}-M\Bigr).
\]
By \eqref{eq:chi0} for every row and \eqref{eq:collision},
\[
\frac{\log\bigl(|\prod_\rho\chi_\rho|_\ell|\det\mathsf T|_\ell\bigr)}{MH}\le-\frac\kappa2\,\frac{\eta^2M}{HN_A(H)}+\frac\kappa{2H}
+\Bigl(\lambda+\frac2{\ell-1}\Bigr)\frac{\log\ell}{v_0}.
\]

\emph{Case 2: more than $(1-\eta)M$ rows have $w\cdot a_\rho>AH$.} Then $\sum_\rho w\cdot a_\rho>(1-\eta)MAH$, so
$\sum_\rho w\cdot(a_\rho-\beta_\rho)>MH(A(1-\eta)-\wbar)$. By \eqref{eq:chi} for every row and the unconditional bound for
$\det\mathsf T$,
\[
\frac{\log\bigl(|\prod_\rho\chi_\rho|_\ell|\det\mathsf T|_\ell\bigr)}{MH}\le-\nu\bigl(A(1-\eta)-\wbar\bigr)+\frac\nu F+
\Bigl(\lambda+\frac2{\ell-1}\Bigr)\frac{\log\ell}{v_0}.
\]
Taking the maximum over the choices gives \eqref{eq:padic}.
\end{proof}

\begin{remark}\label{rem:ledger}
Compared with the archimedean bound \cite[Prop.~4.1]{Kri}, the perturbation gain $\nu(A(1-\eta)-\wbar)$ and the truncation
loss $\nu/F$ are the same; the jet costs $2\log2/v_0$ ($\log2/v_0$ in $\chi$ and $\log2/v_0$ in the test determinants) become
$(\lambda+2/(\ell-1))\log\ell/v_0$ ($\log\ell/((\ell-1)v_0)$ in $\chi$ and $(\lambda+1/(\ell-1))\log\ell/v_0$ in the test
determinants), where the term $\lambda\log\ell/v_0$ is the $\ell$-adic price of the disc radius per jet; the radius costs $100K\rbar/w_0$ and
$\log(200K\rbar)/w_*$ disappear, because all points $j\Xi_\ell$ lie in one disc; the factorials of the exponential series cost
$1/(\ell-1)$ per degree, which lowers the collision rate from $\lambda\log\ell$ to $\kappa$; and the counting factors (the number
of choices and $M!$) disappear. In the archimedean proof the factor $2^{-d}$ is split in two halves, one of which pays for
the sum over tuples and permutations, which leads to the constant $(\log2)/4$; ultrametrically that sum costs nothing, so the
full rate $\kappa$ survives and the comparison of $\binom{n_a}2$ with $n_a^2/2$ gives $\kappa/2$. The price is the convergence
condition $\lambda_\ell>1/(\ell-1)$, which the normalisation $r\mapsto r^{N_P}$ provides.
\end{remark}
\section{Proof of Theorem~\ref{thm:main}}\label{sec:mprime}

Fix $r$, $D$, $P$ as in Theorem~\ref{thm:main}, and let $R=r^{N_P}$, $\Xi_\ell=\log_\ell R$, $\lambda_\ell$ and $\kappa_\ell$ be
as in Section~\ref{sec:normal}. We first prove Theorem~\ref{thm:main} for $R$ and for pairs satisfying a weak coprimality
condition (Proposition~\ref{prop:core}), then deduce $\Xi_\ell\notin\QQ$ (Lemma~\ref{lem:irr}), remove the coprimality condition
(Lemma~\ref{lem:coprime}) and pass from $R$ back to $r$ (Lemma~\ref{lem:transfer}). Replacing $(p,q)$ by $(-p,-q)$, we may
assume $q\ge1$.

\subsection{The archimedean place}
In this section the weights are $w_i=\lceil\log\Ht(p_i,q_i)\rceil$, so that $|p_i|,q_i\le e^{w_i}$. Put
$R_{\max}=\max(R_1,R_2)$.

\begin{lemma}\label{lem:hadamard}
For every choice of $M$ columns,
\[
\frac{\log|\det\widetilde\cM_H|}{MH}\le1-\wbar+\Einf,
\]
where
\begin{multline*}
\Einf=\frac{\Lambda Fm}{v_0}+\frac{(K-1)\log R_{\max}+\log2}{w_0}+\frac{\log2}{w_*}\\
+\sum_{i=1}^m\frac{\log(K+1+\log T_i)}{w_i}+\frac{\log M}{2H}.
\end{multline*}
\end{lemma}

\begin{proof}
For a polynomial $f$ let $\|f\|_1$ be the sum of the absolute values of its coefficients; then $\|fg\|_1\le\|f\|_1\|g\|_1$ and
$|[t^s]f|\le\|f\|_1$. Consider an entry \eqref{eq:cleared} with $\beta\le\alpha$. We have $\|(1+t)^h\|_1=2^h$,
$R_1^{jh}R_2^{(K-1-j)h}\le R_{\max}^{(K-1)h}$, $\binom\alpha\beta\le2^{|\alpha|}$, and
\[
\|jp_i+q_iG_i\|_1\le(K-1)|p_i|+q_i\sum_{1\le n<T_i}\frac1n\le e^{w_i}(K+1+\log T_i).
\]
Hence
\begin{multline*}
\log|\widetilde\cM_H(\rho,\sigma)|\le\log D_H+h\bigl((K-1)\log R_{\max}+\log2\bigr)+|\alpha|\log2\\
+\sum_i(\alpha_i-\beta_i)w_i+\sum_i\alpha_i\log(K+1+\log T_i).
\end{multline*}
For a column, $h\le H/w_0$, $|\alpha|\le w\cdot\alpha/w_*\le H/w_*$, $\alpha_i\le H/w_i$ and
$\sum_i(\alpha_i-\beta_i)w_i=w\cdot\alpha-w\cdot\beta\le H-w\cdot\beta$. With \eqref{eq:DH}, every entry in row $\rho$ satisfies
$\log|\widetilde\cM_H(\rho,\sigma)|\le H-w\cdot\beta_\rho+H(\Einf-(\log M)/(2H))$. By Hadamard's inequality,
$|\det\widetilde\cM_H|\le\prod_\rho\bigl(M^{1/2}\max_\sigma|\widetilde\cM_H(\rho,\sigma)|\bigr)$, and $\sum_\rho w\cdot\beta_\rho=MH\wbar$.
\end{proof}

The archimedean size of the additive centres $jp_i/q_i$ enters only through $|jp_i|\le(K-1)e^{w_i}$, and the choice of the
weights absorbs it. This is why Theorem~\ref{thm:main} needs no window condition.

\subsection{The main step}
Consider pairs $(p,q)\in\ZZ\times\ZZ_{\ge1}$ satisfying
\begin{enumerate}
\item[(C1)] for $\ell\in P$: if $\ell\mid q$ then $v_\ell(p-q\Xi_\ell)=0$.
\end{enumerate}
In particular $v_\ell(q)\cdot v_\ell(p-q\Xi_\ell)=0$ for every $\ell\in P$, hence for every $\ell\in D\cap P$.
Coprime pairs satisfy (C1): if $\ell\mid q$ then $\ell\nmid p$, so $p-q\Xi_\ell$ is an $\ell$-adic unit because $\Xi_\ell\in\ZZ_\ell$.
This is the only place where coprimality enters.

\begin{proposition}\label{prop:core}
Let $\varepsilon>0$. There is no infinite sequence of pairs $(p,q)\in\ZZ\times\ZZ_{\ge1}$ satisfying (C1),
$\Ht(p,q)\to\infty$ and
\begin{equation}\label{eq:badM}
\prod_{\ell\in D}|q|_\ell\cdot\prod_{\ell\in P}|p-q\Xi_\ell|_\ell\le\Ht(p,q)^{-2-\varepsilon}.
\end{equation}
\end{proposition}

\begin{proof}
We may assume $\varepsilon\le1$. Suppose such a sequence exists.

\emph{Profiles.} For a pair put $w=\lceil\log\Ht(p,q)\rceil$ and
\[
\tau_\ell=\frac{v_\ell(q)\log\ell}w\quad(\ell\in D),\qquad\hat\nu_\ell=\min\Bigl(3,\frac{v_\ell(p-q\Xi_\ell)\log\ell}w\Bigr)\quad(\ell\in P),
\]
with $\hat\nu_\ell=3$ if $p=q\Xi_\ell$. Since $q\le\Ht(p,q)$, $\sum_{\ell\in D}\tau_\ell\le\log q/w\le1$. Condition \eqref{eq:badM}
says $\sum_{\ell\in D}v_\ell(q)\log\ell+\sum_{\ell\in P}v_\ell(p-q\Xi_\ell)\log\ell\ge(2+\varepsilon)\log\Ht(p,q)\ge(2+\varepsilon)(w-1)$.
So $\sum_\ell\tau_\ell+\sum_\ell\hat\nu_\ell\ge(2+\varepsilon)(1-1/w)$ if no cap is active, and $\ge3$ otherwise; in both cases
it is at least $s_0:=2+\varepsilon/2$ once $w$ is large. Passing to a subsequence, $\tau_\ell\to\tau_\ell^*$ and
$\hat\nu_\ell\to\nu_\ell$, with
\[
s:=\tau+\nu_P\ge s_0,\qquad\tau=\sum_{\ell\in D}\tau_\ell^*\le1,\qquad\nu_P=\sum_{\ell\in P}\nu_\ell.
\]
By (C1), after passing to a further subsequence, for each $\ell\in D\cap P$ one of the two sequences $v_\ell(q)$,
$v_\ell(p-q\Xi_\ell)$ vanishes identically. Hence the sets $D_+=\{\ell\in D:\tau_\ell^*>0\}$ and $P_+=\{\ell\in P:\nu_\ell>0\}$ are
disjoint. Since $\tau\le1<s_0\le s$, we have $\nu_P>0$ and $P_+\ne\varnothing$.

Fix $\delta>0$, smaller than half of every positive coordinate $\tau_\ell^*$, $\nu_\ell$; it is chosen below. A tail of the
subsequence satisfies
\begin{gather*}
l_\ell w\le v_\ell(q)\log\ell\le u_\ell w\quad(\ell\in D_+),\qquad l_\ell=\tau_\ell^*-\delta,\quad u_\ell=\tau_\ell^*+\delta,\\
v_\ell(p-q\Xi_\ell)\log\ell\ge(\nu_\ell-\delta)w\quad(\ell\in P_+).
\end{gather*}
In particular $v_\ell(p-q\Xi_\ell)>0$ for $\ell\in P_+$, so $\ell\nmid q$ on the tail by (C1). Put
$\tau_-=\sum_{D_+}l_\ell$, $\tau_+=\sum_{D_+}u_\ell$ (so $\tau_+-\tau_-\le2|D|\delta$) and $\nu_P^{-}=\sum_{P_+}(\nu_\ell-\delta)$.

\emph{Parameters.} Apply Lemma~\ref{lem:params} below with $x=s_0-1=1+\varepsilon/2$: this gives rationals
$\theta,A,B,C,\eta$ satisfying \eqref{eq:wedge} and, with $a_\eta=A(1-\eta)$,
\[
g_0:=(s_0-1)(a_\eta-\theta)-(1-a_\eta)>0;\qquad\text{in particular }\theta<a_\eta.
\]
Then choose the data in the following order.
\begin{enumerate}
\item Choose $\delta$ as above with $2|D|\delta\le1/2$, $s-|P|\delta>1$ and
\[
G(\delta):=(\tau_-+\nu_P^{-})a_\eta-(\tau_++\nu_P^{-}-1)\theta-1\ge\frac{g_0}2.
\]
This is possible because $G(\delta)\to sa_\eta-(s-1)\theta-1=(s-1)(a_\eta-\theta)-(1-a_\eta)\ge g_0$ as $\delta\to0$, using
$s\ge s_0$ and $a_\eta>\theta$. Note $\tau_++\nu_P^{-}-1\ge s-|P|\delta-1>0$. Put $\omega_0=\min\{g_0/2,1/2\}$.
\item Choose a rational $F>2/\theta$ with $(3+3|P|)/F<\omega_0/4$.
\item For an integer $m$ put $K=\lfloor C^m\rfloor$, $w_0=B^{-m}$ and $v_0=2K\theta^mw_0$. Then $Kw_0\theta^m/v_0=1/2$, so
\eqref{eq:interp-hyp} holds when $K\ge1$. As $m\to\infty$, $K/w_0\le(CB)^m\to0$, $v_0\to\infty$ exponentially,
$2(m+1)KA^m\to0$ and $\Gamma:=\eta^2(B/A)^m/(2(m+1))\to\infty$ \cite[\S5]{Kri}. Fix $m$ with $K\ge1$,
$\frac{\kappa_\ell}2\Gamma>4$ for every $\ell\in P$, $2(m+1)KA^m<\eta/2$ and
\[
\frac{\Lambda Fm}{v_0}+\frac{(K-1)\log R_{\max}+\log2}{w_0}+\sum_{\ell\in P}\Bigl(\lambda_\ell+\frac2{\ell-1}\Bigr)\frac{\log\ell}{v_0}
<\frac{\omega_0}4.
\]
\item Choose $m$ pairs $(p_i,q_i)$ from the tail, one after another, such that $w_i=\lceil\log\Ht(p_i,q_i)\rceil$ exceeds the
$i$-th threshold of Theorem~\ref{thm:interp} (this is possible because the thresholds do not depend on the centres and
$\Ht(p,q)\to\infty$), and such that
\[
\frac{\log2}{w_*}+\sum_{i=1}^m\frac{\log(K+1+\log T_i)}{w_i}<\frac{\omega_0}4;
\]
this is possible because $T_i$ depends only on $w_i$ and $\log(K+1+\log T_i)/w_i\to0$ as $w_i\to\infty$ at fixed
$(K,F,v_0)$.
\item Let $H\to\infty$ through admissible values, and for each $H$ fix $M$ columns with $\Delta_H\ne0$
(Lemma~\ref{lem:trunc}).
\end{enumerate}
By Lemma~\ref{lem:count} and $v_0=2K\theta^mw_0$, at fixed data
\[
\Phi_H:=\frac{\eta^2M}{HN_A(H)}\to\Gamma,\qquad\frac{K(1+\lfloor H/w_0\rfloor)N_A(H)}M\to2(m+1)KA^m<\frac\eta2;
\]
these limits do not depend on the weights, since $\prod_iw_i$ cancels. So for large admissible $H$ the label cap
\eqref{eq:labelcap} holds.

\emph{The places.} At $\infty$ we use Lemma~\ref{lem:hadamard}. For $\ell\in D_+$, Proposition~\ref{prop:denom} applies with
$l=l_\ell$, $u=u_\ell$ and gives $\log|\det\widetilde\cM_H|_\ell\le-MH(a_\eta l_\ell-u_\ell\wbar)$. For $\ell\in P_+$ we have
$\ell\nmid q_i$, $\ell\nmid R_1R_2$ and $D_H\in\ZZ$, so all the factors in \eqref{eq:detcleared} other than $\Delta_H$ are
$\ell$-integral and $|\det\widetilde\cM_H|_\ell\le|\Delta_H|_\ell$; Proposition~\ref{prop:padic} applies with $\nu=\nu_\ell-\delta$,
since $n_i\log\ell\ge(\nu_\ell-\delta)w_i$.

\emph{Product formula.} Since $\det\widetilde\cM_H$ is a nonzero integer, $\log|\det\widetilde\cM_H|+\sum_{\ell\in S}\log|\det\widetilde\cM_H|_\ell
\ge0$ for every finite set $S$ of primes. Take $S=D_+\cup P_+$, a disjoint union. Dividing by $MH$,
\begin{multline}\label{eq:prodM}
0\le1-\wbar+\Einf-(a_\eta\tau_--\tau_+\wbar)\\
+\sum_{\ell\in P_+}\Bigl[E_\ell+\max\Bigl\{-\frac{\kappa_\ell}2\Phi_H+\frac{\kappa_\ell}{2H},\ -(\nu_\ell-\delta)(a_\eta-\wbar)\Bigr\}\Bigr],
\end{multline}
with $E_\ell=(\nu_\ell-\delta)/F+(\lambda_\ell+2/(\ell-1))\log\ell/v_0$. By the choices above and $\nu_\ell\le3$,
$E:=\Einf+\sum_{\ell\in P_+}E_\ell<3\omega_0/4+(\log M)/(2H)$, and $(\log M)/(2H)\to0$.

\emph{Contradiction.} Since $0\le\wbar\le\theta<a_\eta$ and $\tau_+-\tau_-\le2|D|\delta$,
$a_\eta\tau_--\tau_+\wbar=\tau_-(a_\eta-\wbar)-(\tau_+-\tau_-)\wbar\ge-1/2$. Every gain term $-(\nu_\ell-\delta)(a_\eta-\wbar)$ is
$\le0$, and every collision term is $\le\kappa_\ell/(2H)$. Fix a large admissible $H$.
\begin{itemize}
\item If for some $\ell\in P_+$ the maximum in \eqref{eq:prodM} is the collision term, then
$0\le1+\frac12+E+\sum_{\ell'\in P}\kappa_{\ell'}/(2H)-\frac{\kappa_\ell}2\Phi_H$. As $H\to\infty$ the right side tends to a
number at most $2-\frac{\kappa_\ell}2\Gamma<-2$.
\item Otherwise every maximum is the gain term, and \eqref{eq:prodM} reads
\[
(\tau_-+\nu_P^{-})a_\eta-(\tau_++\nu_P^{-}-1)\wbar-1\le E.
\]
The coefficient of $\wbar$ is negative and $\wbar\le\theta$, so the left side is at least $G(\delta)\ge g_0/2\ge\omega_0$,
while $E<3\omega_0/4+o(1)$.
\end{itemize}
Both cases are impossible for large $H$.
\end{proof}

The parameter lemma used above is the following.

\begin{lemma}[{\cite[Lemma~5.1]{Kri}, \cite[Lemma~4.1]{Yu}}]\label{lem:params}
For every real $x>1$ there are rationals $\theta,A,B,C,\eta$ with $\theta,A,B,\eta\in(0,1)$ and $C>1$ such that
\begin{equation}\label{eq:wedge}
A^2<\theta<A<B<\min\Bigl\{\frac1C,\ C\theta\Bigr\},\qquad C>\frac A\theta,\qquad C\theta<1,
\end{equation}
and $x(A(1-\eta)-\theta)-(1-A(1-\eta))>0$.
\end{lemma}

The conditions \eqref{eq:wedge} imply $CA<1$, $CB<1$, $B>A$ and $C\theta>B$, which give the four limits used in step~3.

\begin{remark}\label{rem:swap}
Heuristically, the proof is the argument of Liu, Jiang and Zhang with the places exchanged. There the arithmetic input is
$|\det\widetilde\cM_H|\ge1$, which leads to the inequality $\nu(a_\eta-\wbar)\le1-\wbar+o(1)$ for the archimedean exponent
$\nu$. Here the product formula $|\det\widetilde\cM_H|\cdot\prod_\ell|\det\widetilde\cM_H|_\ell\ge1$, with Hadamard's inequality at $\infty$,
leads to the same inequality with the $\ell$-adic exponent in place of $\nu$.
\end{remark}

\subsection{Irrationality}
\begin{lemma}\label{lem:irr}
For $\ell\in P$, $\Xi_\ell\notin\QQ$ and $\xi_\ell=\log_\ell r\notin\QQ$.
\end{lemma}

\begin{proof}
This follows from Mahler's theorem \cite{Mah32}; we give a proof by Proposition~\ref{prop:core}. Since $\Xi_\ell=N_P\xi_\ell$, it
suffices to show $\xi_\ell\notin\QQ$. Apply Proposition~\ref{prop:core} with $(D,P)$ replaced by $(\varnothing,\{\ell\})$; then
$R$ is replaced by $R'=r^{N'}$ with $N'=N_{\{\ell\}}$, and $\Xi_\ell$ by $\Xi'_\ell=N'\xi_\ell$. Suppose $\Xi'_\ell=a/b$ with coprime
integers $a,b$, $b\ge1$. Then $\ell\nmid b$ because $\Xi'_\ell\in\ZZ_\ell$, and $a\ne0$ because $\Xi'_\ell\ne0$. Consider the pairs
$(ka,kb)$, $k\ge1$, $\ell\nmid k$. They satisfy (C1) since $\ell\nmid kb$, $\Ht(ka,kb)\to\infty$, and
$|ka-kb\Xi'_\ell|_\ell=0$, so \eqref{eq:badM} holds. This contradicts Proposition~\ref{prop:core}. (With $D=\varnothing$ the
proof of Proposition~\ref{prop:core} uses only $\ell\nmid q_i$, and the additive centres $ja/b$ coincide for all $i$, which
Theorem~\ref{thm:interp} allows.)
\end{proof}

Also $\xi=\log r\notin\QQ$, for instance by the Hermite--Lindemann theorem.

\subsection{Unreduced pairs and the passage from \texorpdfstring{$R$}{R} to \texorpdfstring{$r$}{r}}
For a pair $(p,q)$ with $q\ge1$ write
\[
\mathrm{LHS}_R(p,q)=\prod_{\ell\in D}|q|_\ell\cdot\prod_{\ell\in P}|p-q\Xi_\ell|_\ell,
\]
and $\mathrm{LHS}_r(p,q)$ for the same expression with $\xi_\ell$ in place of $\Xi_\ell$.

\begin{lemma}\label{lem:coprime}
For every $\varepsilon>0$ there is $H_1$ such that $\mathrm{LHS}_R(p,q)>\Ht(p,q)^{-2-\varepsilon}$ for all pairs with $q\ge1$ and
$\Ht(p,q)\ge H_1$.
\end{lemma}

\begin{proof}
Write $(p,q)=g(p',q')$ with $g=\gcd(p,q)$. Since $\prod_{\ell\in S}|g|_\ell\ge1/g$ for every set $S$ of primes,
$\mathrm{LHS}_R(p,q)\ge g^{-2}\mathrm{LHS}_R(p',q')$. If $\Ht(p',q')\ge H_0'$, where $H_0'$ is the threshold that
Proposition~\ref{prop:core} gives for coprime pairs, then $\mathrm{LHS}_R(p,q)>g^{-2}\Ht(p',q')^{-2-\varepsilon}=g^\varepsilon
\Ht(p,q)^{-2-\varepsilon}$. Otherwise $(p',q')$ lies in a finite set $\mathfrak F$, on which $\mathrm{LHS}_R>0$ by
Lemma~\ref{lem:irr} and $q'\ne0$; with $m_{\mathfrak F}=\min_{\mathfrak F}\mathrm{LHS}_R$ we get $\mathrm{LHS}_R(p,q)\ge
m_{\mathfrak F}g^{-2}\ge m_{\mathfrak F}\Ht(p,q)^{-2}$, which exceeds $\Ht(p,q)^{-2-\varepsilon}$ for $\Ht(p,q)$ large.
\end{proof}

The case of bounded $(p',q')$ is exactly where $\Xi_\ell\notin\QQ$ is needed: if $\Xi_\ell=p'/q'$, all multiples $g(p',q')$ would
violate \eqref{eq:main}.

\begin{lemma}\label{lem:transfer}
For every $\varepsilon>0$ there is $H_0$ such that $\mathrm{LHS}_r(p,q)>\Ht(p,q)^{-2-\varepsilon}$ for all pairs with $q\ge1$ and
$\Ht(p,q)\ge H_0$.
\end{lemma}

\begin{proof}
Given $(p,q)$, apply Lemma~\ref{lem:coprime} with $\varepsilon/2$ to $(N_Pp,q)$. Since $N_Pp-q\Xi_\ell=N_P(p-q\xi_\ell)$ and
$|N_P|_\ell\le1$, we have $\mathrm{LHS}_R(N_Pp,q)\le\mathrm{LHS}_r(p,q)$. Also $\Ht(p,q)\le\Ht(N_Pp,q)\le N_P\Ht(p,q)$. Hence
$\mathrm{LHS}_r(p,q)>(N_P\Ht(p,q))^{-2-\varepsilon/2}>\Ht(p,q)^{-2-\varepsilon}$ for $\Ht(p,q)$ large.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:transfer}, after replacing $(p,q)$ by $(-p,-q)$ if $q<0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mu}]
Let $r'=|r|\ell^{-v_\ell(r)}$. This is a positive rational number prime to $\ell$, $r'\ne1$ because $r\notin\pm\ell^\ZZ$, and
$\log_\ell r=\log_\ell r'$. Theorem~\ref{thm:main} with $D=\varnothing$ and $P=\{\ell\}$ gives $\mu_\ell(\log_\ell r')\le2+\varepsilon$
for every $\varepsilon>0$, and Proposition~\ref{prop:sharp}(b) gives $\mu_\ell(\log_\ell r')\ge2$. If $|p|\le\Omega q$, then
$\Ht(p,q)\le\max(\Omega,1)q$, and Theorem~\ref{thm:main} with $\varepsilon/2$ gives $|p-q\log_\ell r|_\ell>(\max(\Omega,1)q)^{-2-\varepsilon/2}
>q^{-2-\varepsilon}$ for large $q$. The last statement is Proposition~\ref{prop:window}.
\end{proof}
\section{The mixed theorem and its corollaries}\label{sec:mixed}

Keep $r$, $D$, $P$, $R=r^{N_P}$, $\Xi=\log R$ and $\Xi_\ell$ as in Section~\ref{sec:mprime}. In this section the weights are
$w_i=\lceil\log q_i\rceil$, as in \cite{Kri,KriR}.

\subsection{The archimedean analytic bound}
Fix $\Omega\ge1$ and $\nu_\infty\ge0$, and suppose that the pairs satisfy
\begin{equation}\label{eq:archhyp}
\Bigl|\Xi-\frac{p_i}{q_i}\Bigr|\le\Omega\,e^{-\nu_\infty w_i}\qquad(1\le i\le m).
\end{equation}
Put $c_0=(\log2)/4$ and $\rbar=1+R_{\max}$, with $R_{\max}=\max(R_1,R_2)$ as in Section~\ref{sec:mprime}.

\begin{proposition}[{\cite[Prop.~4.1]{Kri}}]\label{prop:arch}
Let $0<A,\eta<1$. For every admissible $H$ and every choice of $M$ columns,
\begin{equation}\label{eq:arch}
\frac{\log|\Delta_H|}{MH}\le\Ean+\varrho_H+\max\Bigl\{-\frac{c_0\eta^2M}{HN_A(H)},\ -\nu_\infty\bigl(A(1-\eta)-\wbar\bigr)\Bigr\},
\end{equation}
where
\[
\Ean=\frac{\nu_\infty}F+\frac{2\log2}{v_0}+\frac{100K\rbar}{w_0}+\frac{\log4+\log(K\Omega)+\log(200K\rbar)}{w_*}
\]
and $\varrho_H\to0$ as $H\to\infty$, uniformly in the choice of columns.
\end{proposition}

In \cite[Prop.~4.1]{Kri} the hypothesis is $|\Xi-p_i/q_i|\le q_i^{-\nu}$ with $\nu>0$, and the pairs enter the proof only through
the bound for the perturbations $\varepsilon_{ji}=j(p_i/q_i-\Xi)$ in its first step. Under \eqref{eq:archhyp} that step reads
$|\varepsilon_{ji}|\le(K-1)|\Xi-p_i/q_i|\le K\Omega e^{-\nu_\infty w_i}$ with $\log(K\Omega)\ge0$, in place of
$|\varepsilon_{ji}|<Ke^{\nu-\nu w_i}$, and it gives
\[
\log|\chi_{\rho;a,\gamma,k}|\le-\nu_\infty\,w\cdot(a-\beta)+H\Bigl(\frac{\nu_\infty}F+\frac{\log2}{v_0}+\frac{\log4+\log(K\Omega)}{w_*}\Bigr);
\]
the rest of the proof is unchanged, and it does not use $\nu_\infty>0$ (for $\nu_\infty=0$ the second alternative in
\eqref{eq:arch} is vacuous). The radius $100K\rbar$ depends only on $R$ and $K$, not on the pairs.

To pass from $\Delta_H$ to $\det\widetilde\cM_H$, undo the scaling \eqref{eq:detcleared} as in \cite[proof of Prop.~3.2]{KriR}: each
column has $\sum_i\alpha_i\log q_i\le w\cdot\alpha\le H$ and $h\le H/w_0$; for the rows, $\log q_i>w_i-1$ gives
$\sum_\rho\sum_i\beta_{\rho,i}\log q_i\ge MH(\wbar-\theta/w_*)$; and \eqref{eq:DH} bounds $D_H$. Hence
\begin{equation}\label{eq:archcleared}
\frac{\log|\det\widetilde\cM_H|}{MH}\le1-\wbar+\Ear+\frac{\log|\Delta_H|}{MH},
\end{equation}
where $\Ear=\Lambda Fm/v_0+(K-1)\log R_2/w_0+\theta/w_*$.

\subsection{Proof of Theorem~\ref{thm:mixed}}
\begin{proposition}\label{prop:coremixed}
Let $\Omega\ge1$ and $\varepsilon>0$. There is no infinite sequence of pairs $(p,q)\in\ZZ\times\ZZ_{\ge1}$ satisfying (C1),
$q\to\infty$, $|p-q\Xi|\le\Omega q$ and
\begin{equation}\label{eq:badmixed}
\Bigl|\Xi-\frac pq\Bigr|\cdot\prod_{\ell\in D}|q|_\ell\cdot\prod_{\ell\in P}|p-q\Xi_\ell|_\ell\le q^{-2-\varepsilon}.
\end{equation}
\end{proposition}

\begin{proof}
We list the differences from the proof of Proposition~\ref{prop:core}. Assume $\varepsilon\le1$.

\emph{Profiles.} Put $w=\lceil\log q\rceil$, define $\tau_\ell$ and $\hat\nu_\ell$ with this $w$, and put
$\hat\nu_\infty=\min\bigl(3,\max(0,-\log|\Xi-p/q|/w)\bigr)$. The quantity $\hat\nu_\infty$ equals $-\log|\Xi-p/q|/w$ unless a truncation is
active; the truncation at $0$ only increases it, and if the cap $3$ is active the sum below is at least $3$. So
\eqref{eq:badmixed} gives $\hat\nu_\infty+\sum_\ell\tau_\ell+\sum_\ell\hat\nu_\ell\ge s_0=2+\varepsilon/2$
for $w$ large, as before. Pass to a subsequence with $\hat\nu_\infty\to\nu^*$ and the other profiles convergent, so that
$s=\nu^*+\tau+\nu_P\ge s_0$, and define $D_+$, $P_+$, $\delta$, $\tau_\pm$ and $\nu_P^{-}$ as before. Put $\nu_-=\max(0,\nu^*-\delta)$. On a
tail, $|\Xi-p/q|\le\Omega e^{-\nu_-w}$: if $\nu_-=0$ this is the window, and otherwise $\hat\nu_\infty\ge\nu_->0$ and the cap is
inactive or exceeds $\nu_-$.

\emph{Parameters.} The same as in the proof of Proposition~\ref{prop:core}, with three changes: in step~1,
$G(\delta)=(\nu_-+\tau_-+\nu_P^{-})a_\eta-(\nu_-+\tau_++\nu_P^{-}-1)\theta-1$, which tends to $(s-1)(a_\eta-\theta)-(1-a_\eta)\ge g_0$, and
the condition $s-|P|\delta>1$ is replaced by $s-(|P|+1)\delta>1$, so that $\nu_-+\tau_++\nu_P^{-}-1\ge s-(|P|+1)\delta-1>0$ (recall
$\nu_-\ge\nu^*-\delta$); in
step~3, require in addition $c_0\Gamma>4$, and replace the last condition by
\[
\frac{\Lambda Fm+2\log2}{v_0}+\sum_{\ell\in P}\Bigl(\lambda_\ell+\frac2{\ell-1}\Bigr)\frac{\log\ell}{v_0}+\frac{100K\rbar+(K-1)\log R_2}{w_0}
<\frac{\omega_0}4;
\]
in step~4, choose the pairs with $w_i=\lceil\log q_i\rceil$ above the thresholds and
$(\log4+\log(K\Omega)+\log(200K\rbar)+\theta)/w_*<\omega_0/4$.

\emph{The places.} At $\infty$ we use Proposition~\ref{prop:arch} with $\nu_\infty=\nu_-$, together with \eqref{eq:archcleared}.
At $\ell\in D_+$ and $\ell\in P_+$ we use Propositions~\ref{prop:denom} and~\ref{prop:padic} exactly as before; neither uses the
relation between the weights and the pairs. The product formula with $S=D_+\cup P_+$ gives
\begin{multline}\label{eq:prodmixed}
0\le1-\wbar+E+\varrho_H-(a_\eta\tau_--\tau_+\wbar)+\max\bigl\{-c_0\Phi_H,\ -\nu_-(a_\eta-\wbar)\bigr\}\\
+\sum_{\ell\in P_+}\max\Bigl\{-\frac{\kappa_\ell}2\Phi_H+\frac{\kappa_\ell}{2H},\ -(\nu_\ell-\delta)(a_\eta-\wbar)\Bigr\},
\end{multline}
with $E=\Ear+\Ean+\sum_{\ell\in P_+}E_\ell<3\omega_0/4$ by the choices (the terms $\nu_-/F$ and $(\nu_\ell-\delta)/F$ are covered by
step~2, since $\nu_-,\nu_\ell\le3$). All places use the same $\Delta_H$.

\emph{Contradiction.} If the archimedean maximum is the collision term, \eqref{eq:prodmixed} gives
$0\le\frac32+E+\varrho_H+\sum_\ell\kappa_\ell/(2H)-c_0\Phi_H$, whose right side tends to a number at most $2-c_0\Gamma<-2$. The
$\ell$-adic collision case is as before. In the remaining case,
\[
(\nu_-+\tau_-+\nu_P^{-})a_\eta-(\nu_-+\tau_++\nu_P^{-}-1)\wbar-1\le E+\varrho_H,
\]
and the left side is at least $G(\delta)\ge\omega_0$ because the coefficient of $\wbar$ is negative; this contradicts
$E+\varrho_H<3\omega_0/4+o(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
\emph{Unreduced pairs.} Let $(p,q)=g(p',q')$ with $\gcd(p',q')=1$ and $|p-q\Xi|\le\Omega q$. Then $|\Xi-p/q|$ is unchanged,
$|p'-q'\Xi|\le\Omega q'$, and, as in Lemma~\ref{lem:coprime}, the left side of \eqref{eq:badmixed} at $(p,q)$ is at least $g^{-2}$
times its value at $(p',q')$. If $q'$ is large, Proposition~\ref{prop:coremixed} gives the bound $g^{-2}q'^{-2-\varepsilon}\ge
q^{-2-\varepsilon}$. If $q'$ is bounded, the window bounds $|p'|$, so $(p',q')$ lies in a finite set, on which the left side is
positive because $\Xi\notin\QQ$ and $\Xi_\ell\notin\QQ$ (Lemma~\ref{lem:irr}); then the left side at $(p,q)$ is at least a positive
constant times $g^{-2}\ge q^{-2}$, which exceeds $q^{-2-\varepsilon}$ for large $q$.

\emph{From $R$ to $r$.} Given $(p,q)$ with $|p-q\xi|\le\Omega q$, the pair $(N_Pp,q)$ satisfies $|N_Pp-q\Xi|\le N_P\Omega q$,
$|\Xi-N_Pp/q|=N_P|\xi-p/q|$ and $|N_Pp-q\Xi_\ell|_\ell\le|p-q\xi_\ell|_\ell$. So the left side of \eqref{eq:mixed} is at least
$N_P^{-1}$ times the left side of \eqref{eq:badmixed} at $(N_Pp,q)$, which exceeds $q^{-2-\varepsilon/2}$ for large $q$ by the
unreduced statement for $R$ with window $N_P\Omega$ and $\varepsilon/2$. Since $N_P^{-1}q^{-2-\varepsilon/2}>q^{-2-\varepsilon}$
for large $q$, this proves \eqref{eq:mixed}.
\end{proof}

The archimedean analytic bound is the only place where the window is used; Theorem~\ref{thm:main} avoids it by using
Hadamard's inequality and height weights. For $D=\varnothing$ and $P=\{\ell\}$, Theorem~\ref{thm:mixed} with window
$\Omega+|\xi|$ also gives the window statement of Corollary~\ref{cor:mu}: if $|p|\le\Omega q$, then $|p-q\xi|\le(\Omega+|\xi|)q$ and
$|\xi-p/q|\le\Omega+|\xi|$. On that route a failure of the window statement has $\nu_P\ge2+\varepsilon/2$ by itself, so the proof may
be run with $\nu_-=0$.

\subsection{The corollaries}
\begin{proof}[Proof of Corollary~\ref{cor:roth}]
Let $p\in\ZZ$, $q\ge1$. If $|\xi-p/q|\le1$, then $|p-q\xi|\le q$ and $\Ht(p,q)\le(1+|\xi|)q$, so $q$ is large when $\Ht(p,q)$ is,
and Theorem~\ref{thm:mixed} with $\Omega=1$ gives the left side of \eqref{eq:roth} $>q^{-2-\varepsilon}\ge\Ht(p,q)^{-2-\varepsilon}$. If
$|\xi-p/q|>1$, the minimum is $1$ and \eqref{eq:roth} is \eqref{eq:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:conv}]
If $|\xi-p_k/q_k|\le q_k^{-1-\delta}$ with $0<\delta\le1$, then $|p_k-q_k\xi|\le q_k^{-\delta}\le q_k$, and Theorem~\ref{thm:mixed}
with $\Omega=1$ gives, for every $\varepsilon>0$ and large $k$,
\[
q_k^{-1-\delta}\,s_D(q_k)^{-1}\prod_{\ell\in P}\ell^{-v_\ell(p_k-q_k\log_\ell r)}>q_k^{-2-\varepsilon},
\]
that is, $\log s_D(q_k)+\sum_{\ell\in P}v_\ell(p_k-q_k\log_\ell r)\log\ell<(1-\delta+\varepsilon)\log q_k$. The case $\delta=1$ is the
first statement. Continued-fraction convergents satisfy $|\xi-p_k/q_k|<q_k^{-2}$, and $q_k\to\infty$ because $\xi$ is
irrational.
\end{proof}

\subsection{Linear forms: proof of Theorem~\ref{thm:linear}}
Write $u=u_1/u_2$ and $v=v_1/v_2$ in lowest terms with $u_2,v_2>0$, and let $\pm$ be the sign of $u_1$. Given $(p,q)$ with $q\ge1$,
put $P'=\pm u_2(v_2p-v_1q)$ and $Q'=|u_1|v_2q\ge q$. Then $P'/Q'=(p/q-v)/u$, and
\begin{itemize}
\item $|\log s-P'/Q'|=|x-p/q|/|u|$ and $|P'-Q'\log s|=u_2v_2|p-qx|$;
\item $P'-Q'\log_\ell s=\pm u_2v_2(p-qx_\ell)$, so $|P'-Q'\log_\ell s|_\ell\le|p-qx_\ell|_\ell$;
\item $q\mid Q'$, so $\prod_{\ell\in D}|Q'|_\ell\le\prod_{\ell\in D}|q|_\ell$;
\item $(p,q)\mapsto(P',Q')$ is linear and injective, so $c^{-1}\Ht(p,q)\le\Ht(P',Q')\le c\,\Ht(p,q)$ with $c=c(u,v)\ge1$.
\end{itemize}
So the left side of \eqref{eq:main} for $(x_\ell)$ at $(p,q)$ is at least the left side for $\log_\ell s$ at $(P',Q')$, which by
Theorem~\ref{thm:main} for $s$ (unreduced pairs) with $\varepsilon/2$ exceeds $(c\Ht(p,q))^{-2-\varepsilon/2}>\Ht(p,q)^{-2-\varepsilon}$
for $\Ht(p,q)$ large. For Theorem~\ref{thm:mixed}, a window $|p-qx|\le\Omega q$ gives $|P'-Q'\log s|\le u_2v_2\Omega Q'$, and the
left side of \eqref{eq:mixed} for $(x,x_\ell)$ at $(p,q)$ is at least $|u|$ times the left side for $(\log s,\log_\ell s)$ at $(P',Q')$,
which exceeds $|u|(|u_1|v_2q)^{-2-\varepsilon/2}>q^{-2-\varepsilon}$ for large $q$. Corollaries~\ref{cor:roth} and~\ref{cor:conv}
for $(x,x_\ell)$ follow from these two statements exactly as above, using that $x\notin\QQ$. \qed
\section{Sharpness}\label{sec:sharp}

Keep $r$, $\xi=\log r$ and $\xi_\ell=\log_\ell r$ for $\ell\nmid r_1r_2$. We use Minkowski's convex body theorems \cite[Ch.~III and
VIII]{Cas59} for lattices $\cL\subset\ZZ^2$ of index $I$ (so of covolume $I$).

\begin{proposition}\label{prop:sharp}
\begin{enumerate}
\item[(a)] Let $D,P$ be finite sets of primes with $D\cup P\ne\varnothing$ and $\ell\nmid r_1r_2$ for $\ell\in P$. There are
infinitely many coprime pairs $(p,q)$, $q\ge1$, with $|p-q\xi|\le1/2$ and
\[
\Bigl|\xi-\frac pq\Bigr|\cdot\prod_{\ell\in D}|q|_\ell\cdot\prod_{\ell\in P}|p-q\xi_\ell|_\ell\le q^{-2}.
\]
\item[(b)] Let $P\ne\varnothing$ with $\ell\nmid r_1r_2$ for $\ell\in P$. There are infinitely many coprime pairs $(p,q)$ with
$q\ne0$ and $\prod_{\ell\in P}|p-q\xi_\ell|_\ell\le\Ht(p,q)^{-2}$. In particular $\mu_\ell(\xi_\ell)\ge2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $n\ge1$ let $\cL=\{(p,q)\in\ZZ^2:\ell^n\mid q\ (\ell\in D),\ v_\ell(p-q\xi_\ell)\ge n\ (\ell\in P)\}$. At each prime $\ell$ the
map $(p,q)\mapsto(q\bmod\ell^n,\ p-q\xi_\ell\bmod\ell^n)$, with the components that apply at $\ell$, is onto, so by the Chinese
remainder theorem $\cL$ has index $I=\prod_{\ell\in D}\ell^n\prod_{\ell\in P}\ell^n$. The convex symmetric body
$\{|q|\le2I,\ |p-q\xi|\le1/2\}$ has area $4I$, so it contains a nonzero point of $\cL$. If $q=0$ then $|p|\le1/2$, so $p=0$;
hence $q\ne0$, and we may take $q>0$. Then the left side is at most $(2q)^{-1}I^{-1}\le q^{-2}$, since $q\le2I$. Dividing by
$g=\gcd(p,q)$ multiplies the left side by at most $g^2$ (as in Lemma~\ref{lem:coprime}) and $q$ by $1/g$, so the reduced pair
satisfies the same inequality, and $|p'-q'\xi|\le1/2$. As $n\to\infty$, $q\to\infty$: for bounded $q$ there are finitely many
pairs in the body, each with positive left side (as $\xi,\xi_\ell\notin\QQ$), while the left side is at most $1/(2qI)\to0$. Then
$p/q\to\xi\notin\QQ$, so infinitely many distinct reduced fractions occur.

(b) Let $\cL=\{(p,q):v_\ell(p-q\xi_\ell)\ge n\ (\ell\in P)\}$, of index $I=\prod_{\ell\in P}\ell^n\ge2$. The square
$|p|,|q|\le I^{1/2}$ has area $4I$, so it contains a nonzero $(p,q)\in\cL$. If $q=0$ then $I\mid p$ and $|p|\le I^{1/2}<I$, so
$p=0$; hence $q\ne0$. Then $\prod_P|p-q\xi_\ell|_\ell\le I^{-1}\le\Ht(p,q)^{-2}$. For the reduced pair $(p',q')$,
$\prod_P|p'-q'\xi_\ell|_\ell\le gI^{-1}\le g\Ht(p,q)^{-2}=g^{-1}\Ht(p',q')^{-2}$. Moreover $gI^{-1}\le\Ht(p,q)I^{-1}\le I^{-1/2}\to0$ as
$n\to\infty$, while each fixed coprime pair with $q'\ne0$ has a positive left side, because $\xi_\ell\notin\QQ$
(Lemma~\ref{lem:irr}); so infinitely many distinct reduced pairs occur.
\end{proof}

The same argument as in (b) gives $\mu_\ell(y)\ge2$ for every $y\in\ZZ_\ell\setminus\QQ$. Since $\prod_{\ell\in D}|q|_\ell\le1$,
part (b) shows that the exponent in Theorem~\ref{thm:main} cannot be lowered for any $D$ when $P\ne\varnothing$. Part (a) shows that the exponent in
Theorem~\ref{thm:mixed} cannot be lowered when $D\cup P\ne\varnothing$, and also in Corollary~\ref{cor:roth}, since
$\Ht(p,q)\le(1+|\xi|)q$ for these pairs. (For $D=P=\varnothing$ the corresponding statement is Dirichlet's theorem.)

The window statement of Corollary~\ref{cor:mu} needs more than Minkowski's first theorem, because the minimal points of
the lattices in (b) need not satisfy $|p|\le\Omega q$. We use the lower bound for the first minimum that
Theorem~\ref{thm:main} provides.

\begin{proposition}\label{prop:window}
Let $\ell\nmid r_1r_2$, $\Omega>0$ and $\varepsilon'>0$. There are infinitely many coprime pairs $(p,q)$ with $q\ge1$, $|p|\le\Omega q$
and $|p-q\xi_\ell|_\ell\le q^{-2+\varepsilon'}$.
\end{proposition}

\begin{proof}
Let $0<\varepsilon<\varepsilon'$, and let $\cL_n=\{(p,q):v_\ell(p-q\xi_\ell)\ge n\}$, of index $\ell^n$. Let $\lambda_1\le\lambda_2$ be its
successive minima with respect to the square $[-1,1]^2$.

\emph{First minimum.} Let $(p,q)\in\cL_n$ be nonzero. If $q=0$ then $|p|\ge\ell^n$. If $q\ne0$ and $\Ht(p,q)\ge H_0$, then
Theorem~\ref{thm:main} (for $D=\varnothing$, $P=\{\ell\}$) gives $\Ht(p,q)^{-2-\varepsilon}<|p-q\xi_\ell|_\ell\le\ell^{-n}$. The finitely
many pairs with $q\ne0$ and $\Ht(p,q)<H_0$ have bounded valuation $v_\ell(p-q\xi_\ell)$ (Lemma~\ref{lem:irr}), so they do not lie in
$\cL_n$ for large $n$. Hence $\lambda_1>\ell^{n/(2+\varepsilon)}$ for large $n$.

\emph{Second minimum.} Minkowski's second theorem gives $\lambda_1\lambda_2\cdot4\le4\ell^n$, so $\lambda_2\le\ell^{n(1+\varepsilon)/(2+\varepsilon)}$.

\emph{A point in the cone.} Let $b_1,b_2\in\cL_n$ be linearly independent with $\|b_i\|_\infty\le\lambda_2$. The parallelogram
$\{xb_1+yb_2:x,y\in[-\frac12,\frac12)\}$ is a fundamental domain for $\ZZ b_1+\ZZ b_2\subseteq\cL_n$, and its points have both
coordinates in $[-\lambda_2,\lambda_2]$. So every square $c+[-\lambda_2,\lambda_2]^2$ contains a point of $\cL_n$: write $c=x+f$ with
$x\in\ZZ b_1+\ZZ b_2$ and $f$ in the parallelogram; then $x=c-f$ lies in the square. Take the square
$[-\lambda_2,\lambda_2]\times[c_1\lambda_2,(c_1+2)\lambda_2]$ with $c_1=\max(1,1/\Omega)$. Its points satisfy $|p|\le\lambda_2\le\Omega c_1\lambda_2\le\Omega q$
and $\lambda_2\le q\le(c_1+2)\lambda_2$.

\emph{Bound.} For such a point, $|p-q\xi_\ell|_\ell\le\ell^{-n}\le\lambda_2^{-(2+\varepsilon)/(1+\varepsilon)}\le((c_1+2)/q)^{(2+\varepsilon)/(1+\varepsilon)}$. For $n$
large, $q\ge\lambda_2\ge c_1+2$ (as $\lambda_2\ge\lambda_1\to\infty$), so $(c_1+2)/q\le1$, and $(2+\varepsilon)/(1+\varepsilon)\ge2-\varepsilon$
gives $|p-q\xi_\ell|_\ell\le((c_1+2)/q)^{2-\varepsilon}$. Dividing by $g=\gcd(p,q)$ keeps $|p'|\le\Omega q'$ and gives
$|p'-q'\xi_\ell|_\ell\le g|p-q\xi_\ell|_\ell\le(c_1+2)^2g^{-1+\varepsilon}q'^{-2+\varepsilon}\le(c_1+2)^2q'^{-2+\varepsilon}$.

\emph{Infinitely many.} We have $g\le q\le(c_1+2)\lambda_2$, so $|p'-q'\xi_\ell|_\ell\le g\ell^{-n}\le(c_1+2)\ell^{-n/(2+\varepsilon)}\to0$
as $n\to\infty$, while each fixed coprime pair with $q'\ne0$ has a positive value. So infinitely many distinct coprime pairs
occur, and $q'\to\infty$ along them, since only finitely many coprime pairs have bounded $q'$ and $|p'|\le\Omega q'$. For $q'$
large, $(c_1+2)^2q'^{-2+\varepsilon}\le q'^{-2+\varepsilon'}$.
\end{proof}

\begin{remark}\label{rem:nobelow2}
Within Yu's parametrisation, the method cannot prove an exponent below $2$, consistently with Proposition~\ref{prop:sharp}.
Indeed, with $K=\lfloor C^m\rfloor$, $w_0=B^{-m}$ and $v_0=2K\theta^mw_0$, the limits in the proofs need $B>A$ (so that
$\Gamma\to\infty$), $B<C\theta$ (so that $v_0\to\infty$, which controls $D_H$, the jet costs and $E_\ell$) and $CB<1$ (so that
$K/w_0\to0$, which controls the twist by $R_2$ and the radius). These force $A^2<B^2<C\theta\cdot C^{-1}=\theta$. The final
contradiction needs $(s-1)(a_\eta-\theta)>1-a_\eta$ with $a_\eta<A$; since $(1-a)/(a-\theta)$ decreases in $a$,
\[
s-1>\frac{1-A}{A-\theta}>\frac{1-A}{A-A^2}=\frac1A>1,
\]
so $s>2$. This holds with or without the label cap $CA<1$, so for Theorems~\ref{thm:main} and~\ref{thm:mixed} alike. It is
a statement about this parametrisation, not about every interpolation-determinant scheme.
\end{remark}
\section{The numerator half and the \texorpdfstring{$\ell$}{l}-adic targets}\label{sec:targets}

The full Ridout inequality for $\xi=\log r$ would be $|\xi-p/q|>s_P(|p|)\,s_D(q)\,q^{-2-\varepsilon}$. For $\pi$, Yu \cite{YuR}
obtains the numerator factor from a second row decomposition of the cleared interpolation matrix, whose vectors do not depend
on the interpolation index $j$; this comes from $e^{2\pi\mathrm ij}=1$, which makes all multiplicative centres equal to $1$.
For $\log r$ the multiplicative centres $r^j$ move with $j$, and \cite[\S6]{KriR} shows that this is a genuine obstruction for
the method:
\begin{itemize}
\item \emph{Wall F} \cite[Props.~6.1 and~6.2]{KriR} (proved, given Theorem~\ref{thm:interp}). When the numerators $p_i$ are
replaced by $0$, the cleared matrix keeps full row rank, because Theorem~\ref{thm:interp} allows arbitrary additive centres.
Consequently no row decomposition of Yu's type (valid on all columns, with the power of $\ell$ entering through the numerators)
gives any numerator gain.
\item \emph{Walls S and P} \cite[Remark~6.3]{KriR} (heuristic). A numerator valuation without such a decomposition appears only in
parameter regimes that the weight separation of Theorem~\ref{thm:interp} excludes; and making the multiplicative centres
$\ell$-adically close, by replacing $r$ by a high power, costs at least as much at the archimedean place as it gains at $\ell$.
\end{itemize}

Theorem~\ref{thm:mixed} is not a numerator result.

\begin{proposition}\label{prop:nonum}
Let $\ell\nmid r_1r_2$, and let $p,q$ be integers with $\ell\nmid q$ and $v_\ell(p)\ne v_\ell(\xi_\ell)$. Then
$v_\ell(p-q\xi_\ell)=\min(v_\ell(p),v_\ell(\xi_\ell))\le v_\ell(\xi_\ell)$, so $|p-q\xi_\ell|_\ell\ge|\xi_\ell|_\ell$.
\end{proposition}

\begin{proof}
$v_\ell(q\xi_\ell)=v_\ell(\xi_\ell)$, and the ultrametric inequality is an equality for summands of distinct valuations.
\end{proof}

So divisibility of $p$ by a large power of $\ell$ changes the left side of \eqref{eq:mixed} by a bounded factor only, and
Theorems~\ref{thm:main} and~\ref{thm:mixed} say nothing about the numerator form; the statement of \cite[\S6]{KriR} stands.

\subsection*{The targets seen by the method}
In Ridout's theorem the factor $s_D(q)$ measures how close $p/q$ is $\ell$-adically to $\infty$, and the factor $s_P(|p|)$ how
close it is to $0$. For $\log r$ the interpolation method admits the first target \cite{KriR} and the target $\log_\ell r$
(Theorem~\ref{thm:mixed}), but not the target $0$ (wall~F). We offer the following heuristic explanation. In the proof of
Proposition~\ref{prop:padic}, the $\ell$-adic limit points of the interpolation data are $(R^j(1+t),\,jp_i/q_i+G_i(t))$, and the
analytic curve that the auxiliary polynomial is forced to vanish along is $X=\log_\ell Y$: when $p_i/q_i$ is $\ell$-adically close to
$\log_\ell R$, the points lie close to the curve, and the vanishing propagates (Corollary~\ref{cor:formal} is the exact statement).
So the $\ell$-adic target dictated by the method is the $\ell$-adic logarithm of the multiplicative centres. For $\pi$ the
multiplicative centres equal $1$ and $\log_\ell1=0$, which is why the numerator form appears there; for $\log r$ the target is
$\log_\ell r$. In this sense Theorem~\ref{thm:mixed} is the counterpart for $\log r$ of the numerator half of Yu's theorem.

The two sides behave oppositely with respect to the parameter regime. Weight separation, which Theorem~\ref{thm:interp}
requires and which is what excludes numerator gains (wall~S), costs nothing at $\ell$: all points $j\Xi_\ell$ lie in one
$\ell$-adic disc, so the $\ell$-adic analytic bound has no radius term, and the collision term
$\frac{\kappa_\ell}2\eta^2M^2/N_A(H)$ grows in Yu's regime exactly like the archimedean one.

\smallskip\noindent\textbf{Open problem.} Let $P\ne\varnothing$ be a finite set of primes. Is it true that
$|\log r-p/q|>s_P(|p|)\,q^{-2-\varepsilon}$ for all large $q$ and all $p\ne0$? By wall~F, a proof would need either a zero estimate
without separated weights or a different auxiliary construction.
\section{Numerical evidence}\label{sec:numerics}

The computations below test the statements and one step of the proof at finite size; the proof does not depend on them.
The scripts are in the ancillary folder \texttt{code/} (subfolders \texttt{falsity/} and \texttt{toy/}). All valuations are
computed in exact integer arithmetic. The $\ell$-adic logarithm $\xi_\ell=\log_\ell r$ is computed modulo a fixed power of $\ell$ from the series
for $\log_\ell(r^{N_\ell\ell^{40}})$ followed by exact division ($N_\ell=\ell-1$ for odd $\ell$, $N_2=2$); the script
\texttt{selftest.py} checks independence of the auxiliary exponent, the additivity $\log_\ell2+\log_\ell3=\log_\ell6$ ($\ell=5,7,101$)
and $\log_23+\log_25=\log_215$, and $\exp_7(6\log_72)=2^6$ in $\ZZ_7$. Tests 1 and 2 use the nine pairs
\[
(r,\ell)\in\{(2,3),(2,5),(2,7),(2,101),(3,2),(3,5),(3/2,5),(5/7,3),(10,3)\}.
\]

\subsection{Test 1: Theorem~\ref{thm:main} for \texorpdfstring{$D=\varnothing$}{D empty}, \texorpdfstring{$P=\{\ell\}$}{P=\{l\}}}
For each $n\le n_{\max}$ the script \texttt{m1.py} computes exactly the minimal height
\[
H_n=\min\{\max(|p|/\Omega,|q|):(p,q)\in\cL_n,\ q\ne0\},
\]
where $\cL_n=\{(p,q):v_\ell(p-q\xi_\ell)\ge n\}$, from the relative minima of $\cL_n$ (the extended Euclidean algorithm on $(\ell^n,\xi_\ell\bmod\ell^n)$). Every pair with
$v_\ell(p-q\xi_\ell)\ge n$ lies in $\cL_n$, so for $\Omega=1$ the supremum of $v_\ell(p-q\xi_\ell)\log\ell/\log\Ht(p,q)$ over all pairs
with $v_\ell(p-q\xi_\ell)\le n_{\max}$ equals $\max_{n\le n_{\max}}n\log\ell/\log H_n$: the test is exhaustive in this range, including pairs
outside any window. We record the excess $n\log\ell/\log H_n-2$ and the defect $n\log\ell-2\log H_n$ (in nats). For comparison,
the same is computed for a quadratic irrationality in $\ZZ_\ell$ ($\sqrt7$, $\sqrt6$, $\sqrt2$, $\sqrt5$ for $\ell=3,5,7,101$, and
$\sqrt[3]3\in\ZZ_2$) and for two seeded random elements of $\ZZ_\ell$. We used $n_{\max}=2000$ for all pairs (heights up to about
$\ell^{1000}$), $n_{\max}=4000$ for $(2,3)$ and $(5/7,3)$, $n_{\max}=6000$ for $(3,2)$, and also $\Omega=10$ for $(2,5)$ and $(2,101)$.

\begin{center}
\small
\begin{tabular}{lccccc}
\toprule
$(r,\ell)$, $n_{\max}$, $\Omega$ & defect & excess & KS & alg.\ defect & random defects\\
\midrule
$(10,3)$, $2000$, $1$ & $11.27$ & $0.0145$ & $0.025$ & $1.95$ & $9.64$, $6.60$\\
$(2,101)$, $2000$, $1$ & $8.22$ & $0.0022$ & $0.022$ & $1.61$ & $9.08$, $8.33$\\
$(2,101)$, $2000$, $10$ & $12.83$ & $0.0038$ & $0.012$ & $4.61$ & $13.69$, $11.38$\\
$(2,3)$, $2000$, $1$ & $6.24$ & $0.0082$ & $0.027$ & $1.95$ & $7.76$, $9.94$\\
$(2,3)$, $4000$, $1$ & $9.43$ & $0.0059$ & $0.018$ & $1.95$ & $8.41$, $6.88$\\
$(2,5)$, $2000$, $1$ & $9.34$ & $0.0077$ & $0.021$ & $1.79$ & $8.33$, $7.35$\\
$(2,5)$, $2000$, $10$ & $10.13$ & $0.0086$ & $0.023$ & $4.61$ & $9.92$, $9.22$\\
$(2,7)$, $2000$, $1$ & $7.94$ & $0.0054$ & $0.023$ & $0.69$ & $8.82$, $7.50$\\
$(3/2,5)$, $2000$, $1$ & $7.77$ & $0.0070$ & $0.023$ & $1.79$ & $7.97$, $7.25$\\
$(3,2)$, $2000$, $1$ & $8.80$ & $0.0117$ & $0.021$ & $6.47$ & $7.01$, $7.19$\\
$(3,2)$, $6000$, $1$ & $8.80$ & $0.0047$ & $0.015$ & $6.97$ & $7.23$, $7.19$\\
$(3,5)$, $2000$, $1$ & $7.45$ & $0.0085$ & $0.027$ & $1.79$ & $11.62$, $10.77$\\
$(5/7,3)$, $2000$, $1$ & $8.69$ & $0.0106$ & $0.014$ & $1.95$ & $9.20$, $7.18$\\
$(5/7,3)$, $4000$, $1$ & $8.69$ & $0.0045$ & $0.020$ & $1.95$ & $9.17$, $6.68$\\
\bottomrule
\end{tabular}
\end{center}

The columns give, for $\log_\ell r$, the maximal defect over all levels, the maximal excess over the levels whose minimal
height lies in the upper half of the height range (on the logarithmic scale), and the two-sample Kolmogorov--Smirnov distance (KS) between the defects of $\log_\ell r$ and those of the
pooled random controls; then the maximal defects of the algebraic control and of the two random controls. The defect of
$\log_\ell r$ stays bounded by $6$--$13$ nats, within a few nats of the logarithm of the number of levels, exactly like the random
controls; the excess decreases as $n_{\max}$ grows; and the distribution of defects is indistinguishable from that of random elements
of $\ZZ_\ell$ (KS distance $0.012$--$0.027$, comparable to the KS distances $0.009$--$0.028$ of each random control against the
pool, which contains that control and so biases these values downwards). The quadratic controls have bounded defects
($\le1.95$ nats for $\Omega=1$) and are clearly separated from random; the cubic control $\sqrt[3]3\in\ZZ_2$ behaves like random.
About half of the minimisers ($48.7$--$52.0\%$) lie in the window $|p|\le\Omega q$, so the regime outside the window, which is the new content of
Theorem~\ref{thm:main} compared with Theorem~\ref{thm:mixed}, is tested as much as the window regime.

\subsection{Test 2: Theorem~\ref{thm:mixed}}
For coprime $(p,q)$ with $|\xi-p/q|\le1$ put
$\epsilon(p,q)=\bigl(-\log|\xi-p/q|+v_\ell(p-q\xi_\ell)\log\ell\bigr)/\log q-2$. The script \texttt{mixed.py} enumerates, for every level
$n$, the best approximations of the line $p=q\xi$ inside $\cL_n$ (continued-fraction convergents of
$(\xi_\ell\bmod\ell^n-\xi)/\ell^n$, computed from rigorous rational enclosures of $\xi$), for $q\le10^{400}$. The enumerated set does not contain every pair, but the limit superior of $\epsilon$ over all coprime pairs equals that over
the enumerated set. Indeed, write $\epsilon=-\log(|p-q\xi|\,q\,\ell^{-v})/\log q$ with $v=v_\ell(p-q\xi_\ell)$; a pair with
$\epsilon>0$ is dominated by an enumerated best approximation $(p',q')$ in $\cL_v$ ($q'\le q$, $|p'-q'\xi|\le|p-q\xi|$,
$v_\ell(p'-q'\xi_\ell)\ge v$), which then has $\epsilon(p',q')\ge\epsilon(p,q)$, and a fixed $(p',q')$ dominates only pairs with
$\epsilon\le-1+o(1)$ as $q\to\infty$ (see the docstring of \texttt{mixed.py}). \texttt{verify\_mixed.py} checks this by brute force
for $q\le600$. As controls, $\xi$ is replaced by $\pi$ or $\sqrt2$, and $\xi_\ell$ by a random element of $\ZZ_\ell$. The table gives the
maximum of $\epsilon$ over the enumerated pairs in three ranges of $\log_{10}q$, for $(\log r,\log_\ell r)$ and for the largest of the
three controls.

\begin{center}
\small
\begin{tabular}{lcccccc}
\toprule
& \multicolumn{3}{c}{$(\log r,\log_\ell r)$} & \multicolumn{3}{c}{max over controls}\\
$(r,\ell)$ & $50$--$100$ & $200$--$250$ & $350$--$400$ & $50$--$100$ & $200$--$250$ & $350$--$400$\\
\midrule
$(10,3)$ & $0.0722$ & $0.0251$ & $0.0148$ & $0.0661$ & $0.0252$ & $0.0170$\\
$(2,101)$ & $0.0551$ & $0.0212$ & $0.0120$ & $0.0623$ & $0.0265$ & $0.0177$\\
$(2,3)$ & $0.0590$ & $0.0259$ & $0.0146$ & $0.0637$ & $0.0234$ & $0.0151$\\
$(2,5)$ & $0.0647$ & $0.0215$ & $0.0150$ & $0.0733$ & $0.0259$ & $0.0171$\\
$(2,7)$ & $0.0648$ & $0.0207$ & $0.0175$ & $0.0754$ & $0.0226$ & $0.0150$\\
$(3/2,5)$ & $0.0680$ & $0.0218$ & $0.0122$ & $0.0726$ & $0.0237$ & $0.0153$\\
$(3,2)$ & $0.0790$ & $0.0216$ & $0.0128$ & $0.0747$ & $0.0253$ & $0.0148$\\
$(3,5)$ & $0.0635$ & $0.0268$ & $0.0128$ & $0.0860$ & $0.0245$ & $0.0160$\\
$(5/7,3)$ & $0.0645$ & $0.0247$ & $0.0165$ & $0.0750$ & $0.0297$ & $0.0149$\\
\bottomrule
\end{tabular}
\end{center}

In every case the maximum of $\epsilon$ decreases with $q$ in the same way for the target and for the controls, and the
maximal defect $\epsilon\log q$ stays at $8$--$16$ nats in every range for all combinations. The target exceeds the largest
control in $6$ of the $27$ cells, by at most $0.0061$, and lies below it in the other $21$; there is no systematic excess. These are finite-size tests: they show no counterexample and no target-specific excess, and are consistent with
the exponent $2$; they are not evidence about the asymptotic exponent beyond that.

\subsection{An exact toy model of Proposition~\ref{prop:padic}}
The script \texttt{toy.py} builds the cleared matrix \eqref{eq:cleared} for $m=1$ on full boxes of indices
($j<K$, $s<S$, $\beta<B$, $h\le D_0$, $\alpha\le A_0$), with $q=1000003$, $\ell\in\{17,101\}$ and $r\in\{102,105/4,1+101^2\}$
(for $\ell=17$, $r=18$), all with $r\equiv1\pmod\ell$, and computes the $\ell$-adic valuation of its determinant exactly, modulo a
power of $\ell$ that is increased until every pivot is certified. With $p$ chosen so that $p\equiv q\xi_\ell$ modulo $\ell^{6000}$, so that
the perturbations $\varepsilon_{ji}$ are $\ell$-adically negligible, only the identity choices ($\gamma=0$, $a=\beta$) survive in
\eqref{eq:transl}, and the valuation is that of a test determinant of Step~3. In all $15$ configurations
(\texttt{analyze.py}; $32\le M\le96$) it equals
\[
\lambda_\ell\,B\,\frac{K(K-1)}2\,S^2-B\sum_{d<KS}v_\ell(d!),
\]
the valuation one expects for a confluent Vandermonde determinant in the points $j\xi_\ell$ (each of multiplicity $S$),
corrected by the factorials of the exponential series; this includes the factorial terms for $\ell=17$ and the doubling for
$\lambda_\ell=2$. The lower bound for the valuation given by Step~3, that is \eqref{eq:collision} with the actual jet orders
$e_\rho$ in place of $H/v_0$, namely $B\bigl[(\lambda_\ell-\frac1{\ell-1})\binom{KS}2-(\lambda_\ell+\frac1{\ell-1})K\binom S2\bigr]$, lies below it in
every case (for example $2235.8<2304$ for $(K,S,B)=(2,48,1)$, $\ell=101$, and $210<241$ for $(2,16,1)$, $\ell=17$). For small
$n=v_\ell(p-q\xi_\ell)$ (up to about one eighth of the point where the valuation saturates) the valuation is at least $92\%$ of
the valuation in the model with all multiplicative centres equal to $1$, which is exactly linear in $n$; this is consistent
with the gain term $\nu(A(1-\eta)-\wbar)$ of Proposition~\ref{prop:padic}. The toy has $m=1$, $K\le3$ and full boxes;
it does not test the dichotomy, the interpolation regime or the arithmetic at the denominator primes.
\section{Formal verification}\label{sec:lean}

The single-prime case of the main results is formally verified in Lean~4 (version \texttt{v4.34.1}) with Mathlib (commit
\texttt{d13f23b}). The code is available at \leanurl{} (commit \leancommit). The statements are written in a file that
imports only Mathlib. In that file, for a prime $\ell$ and $r\in\QQ_{>0}\setminus\{1\}$ with $\ell\nmid r_1r_2$, the logarithm
$\log_\ell r$ is defined by the series of Section~\ref{sec:intro}: it is $\frac1N\sum_{k\ge1}(-1)^{k-1}(r^N-1)^k/k$ in
$\QQ_\ell$, with $N=\ell-1$ for odd $\ell$ and $N=2$ for $\ell=2$. The development proves that this series converges. It
proves the following, using only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}:
\begin{itemize}
\item Theorem~\ref{thm:main} for $D=\varnothing$ and $P=\{\ell\}$;
\item Theorem~\ref{thm:mixed} for $D=\varnothing$ and $P=\{\ell\}$, for every window $\Omega>0$;
\item Corollary~\ref{cor:roth} for $D=\varnothing$ and $P=\{\ell\}$;
\item $\log_\ell r\notin\QQ$ (Lemma~\ref{lem:irr});
\item Proposition~\ref{prop:sharp}(b) for $P=\{\ell\}$, in the following form: for every $H_0$ there is a coprime pair
$(p,q)$ with $q\ne0$, $\Ht(p,q)\ge H_0$ and $|p-q\log_\ell r|_\ell\le\Ht(p,q)^{-2}$.
\end{itemize}
The first and the last item give $\mu_\ell(\log_\ell r)=2$ by the two-line argument in the proof of
Corollary~\ref{cor:mu}. The exponent $\mu_\ell$ itself is not defined in the formal development. There is no
\texttt{sorry} in the development or in the code it imports.

The development builds on the Lean proofs that accompany \cite{RLog,Kri,KriR}. From them it takes the interpolation theorem
(Theorem~\ref{thm:interp}), the parameter construction, the archimedean analytic bound, the arithmetic inputs and Theorem~R
of \cite{KriR}. The following are proved in the development itself:
\begin{itemize}
\item the $\ell$-adic exponential identity $R^k=\sum_n(k\log_\ell R)^n/n!$;
\item the new $\ell$-adic analytic bound (Proposition~\ref{prop:padic});
\item the integrality of the cleared matrix and the Hadamard-type upper bound;
\item the product-formula argument;
\item the reductions of Section~\ref{sec:mprime}.
\end{itemize}
The formal proof differs from the text in two points, neither of which weakens a statement. First, the archimedean bound is
used only where $|\log R-p/q|\le1$, through the bound of \cite{RLog}; pairs with $|\log R-p/q|>1$ are handled by
Theorem~\ref{thm:main}. Second, the profile argument uses a finite partition of the exponents in place of compactness.

The following are not formalised:
\begin{itemize}
\item the cases of Theorems~\ref{thm:main} and~\ref{thm:mixed} and of Corollary~\ref{cor:roth} with several primes or
with $D\ne\varnothing$;
\item Corollary~\ref{cor:mu} for $r<0$ or $\ell\mid r_1r_2$, and its second statement (the window $|p|\le\Omega q$);
\item Corollary~\ref{cor:conv}, Theorem~\ref{thm:linear} and Proposition~\ref{prop:sharp}(a);
\item the numerical checks of Section~\ref{sec:numerics}.
\end{itemize}
The formal proofs are AI-generated and have not been read by a human expert. An independent AI check confirmed that the
formal statements match the single-prime cases above. The formal proof has not been replayed in an independent kernel.

\subsection*{Acknowledgements}
The proof, the computations, the formalisation and the text were produced with the help of Claude (Anthropic), an AI
system. Independent AI review passes checked the argument and the text, and an independent AI check compared the formal
statements with this paper. Any errors are the author's responsibility.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{Bom81}
Enrico Bombieri, \emph{On {$G$}-functions}, Recent Progress in Analytic Number
  Theory, Vol. 2 (Durham, 1979), Academic Press, London, 1981, pp.~1--67.

\bibitem{BL96}
Yann Bugeaud and Michel Laurent, \emph{Minoration effective de la distance
  $p$-adique entre puissances de nombres alg\'ebriques}, J. Number Theory
  \textbf{61} (1996), no.~2, 311--342.

\bibitem{Cas59}
J.~W.~S. Cassels, \emph{An introduction to the geometry of numbers},
  Grundlehren der mathematischen Wissenschaften, vol.~99, Springer-Verlag,
  Berlin, 1959.

\bibitem{Chu30820}
Gregory~V. Chudnovsky, \emph{Linear forms in logarithms of rational numbers: an
  ineffective measure with the best possible exponent}, Preprint,
  arXiv:2611.30820, 2026.

\bibitem{Fli77}
Yuval~Z. Flicker, \emph{On $p$-adic {$G$}-functions}, J. London Math. Soc. (2)
  \textbf{15} (1977), no.~3, 395--402.

\bibitem{Han72}
Denis Hanson, \emph{On the product of the primes}, Canad. Math. Bull.
  \textbf{15} (1972), no.~1, 33--37.

\bibitem{HMV93}
A.~Heimonen, T.~Matala-aho, and K.~V{\"a}{\"a}n{\"a}nen, \emph{On irrationality
  measures of the values of {G}auss hypergeometric function}, Manuscripta Math.
  \textbf{81} (1993), 183--202.

\bibitem{Kaw19}
Makoto Kawashima, \emph{Linear independence of values of logarithms revisited},
  Preprint, arXiv:1904.01737, 2019.

\bibitem{KP23}
Makoto Kawashima and Anthony Po{\"e}ls, \emph{Pad\'e approximation for a class
  of hypergeometric functions and parametric geometry of numbers}, J. Number
  Theory \textbf{243} (2023), 646--687.

\bibitem{KT07}
Dmitry Kleinbock and George Tomanov, \emph{Flows on {$S$}-arithmetic
  homogeneous spaces and applications to metric {D}iophantine approximation},
  Comment. Math. Helv. \textbf{82} (2007), no.~3, 519--581.

\bibitem{Kob84}
Neal Koblitz, \emph{$p$-adic numbers, $p$-adic analysis, and zeta-functions},
  second ed., Graduate Texts in Mathematics, vol.~58, Springer-Verlag, New
  York, 1984.

\bibitem{Kri}
Shawn Krisman, \emph{The base-$b$ irrationality exponent of the logarithm of a
  rational number is one}, Preprint, Hexagon 2612.00426v1, with Lean code,
  \url{https://github.com/telaviv/log-base-b-irrationality-exponent}, 2026.

\bibitem{KriR}
\bysame, \emph{Ridout's theorem for logarithms of rational numbers: the
  denominator form}, Preprint\ridoutid, with Lean code,
  \url{https://github.com/telaviv/log-ridout-theorem}, 2026.

\bibitem{Lan83}
Serge Lang, \emph{Fundamentals of {D}iophantine geometry}, Springer-Verlag, New
  York, 1983.

\bibitem{Lau91}
Michel Laurent, \emph{Sur quelques r\'{e}sultats r\'{e}cents de transcendance},
  Ast\'{e}risque \textbf{198--200} (1991), 209--230.

\bibitem{LJZ}
Jingwen Liu, Kai Jiang, and Pingwen Zhang, \emph{Irrationality exponents of
  logarithms of positive rational numbers}, Preprint, arXiv:2610.10192v3, 2026.

\bibitem{Lut55}
\'Elisabeth Lutz, \emph{Sur les approximations diophantiennes lin\'eaires
  {$P$}-adiques}, Actualit\'es Sci. Ind., no. 1224, Hermann, Paris, 1955.

\bibitem{Mah32}
Kurt Mahler, \emph{Ein {B}eweis der {T}ranszendenz der {$P$}-adischen
  {E}xponentialfunktion}, J. Reine Angew. Math. \textbf{169} (1932), 61--66.

\bibitem{OAI}
{OpenAI}, \emph{The irrationality exponent of $\pi$ is $2$}, Preprint,
  September 24, 2026, GitHub revision \texttt{3344da5}, with Lean code,
  \url{https://github.com/openai/math/blob/main/preprints/The-irrationality-exponent-of-pi-is-2-September-24-2026/paper.pdf},
  2026.

\bibitem{PS21}
Neea Paloj{\"a}rvi and Louna Sepp{\"a}l{\"a}, \emph{A $p$-adic lower bound for
  a linear form in logarithms}, Int. J. Number Theory \textbf{19} (2023),
  no.~2, 261--291, arXiv:2107.00971.

\bibitem{Rid57}
D.~Ridout, \emph{Rational approximations to algebraic numbers}, Mathematika
  \textbf{4} (1957), no.~2, 125--131.

\bibitem{Rid58}
\bysame, \emph{The $p$-adic generalization of the {T}hue--{S}iegel--{R}oth
  theorem}, Mathematika \textbf{5} (1958), no.~1, 40--48.

\bibitem{Rob00}
Alain~M. Robert, \emph{A course in $p$-adic analysis}, Graduate Texts in
  Mathematics, vol. 198, Springer-Verlag, New York, 2000.

\bibitem{Roy20}
Damien Roy, \emph{Simultaneous approximation to values of the exponential
  function over the adeles}, Math. Ann. \textbf{377} (2020), no.~3--4,
  1057--1093.

\bibitem{Vaa18}
Keijo V{\"a}{\"a}n{\"a}nen, \emph{Pad\'e approximations of a class of
  {$G$}-functions and some applications}, Preprint, arXiv:1807.10011, 2018.

\bibitem{Yu}
Yin-Kai Yu, \emph{The base-$b$ irrationality exponent of $\pi$ is one},
  Preprint, Hexagon 2612.00356v3, with Lean code,
  \url{https://github.com/YinkaiYu/pi-base-b-irrationality-exponent}, 2026.

\bibitem{YuR}
\bysame, \emph{Ridout's theorem for $\pi$}, Preprint, Hexagon 2612.00506v1,
  with Lean code, \url{https://github.com/YinkaiYu/pi-ridout-theorem}, 2026.

\bibitem{RLog}
{Zhuying (curator)}, \emph{Rational logarithms: {AI}-generated proofs and
  {L}ean formalization}, GitHub repository,
  \url{https://github.com/r52367950-max/rational-log-irrationality}, commit
  \texttt{f8f03e2}, 2026.

\end{thebibliography}
\end{document}